\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{26,64,96}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Joint secondary periods and their realization on a fixed manifold},
pdfauthor={Nuutti Kuosa},
pdfkeywords={foliation, secondary characteristic class, Haefliger structure, period, regularization}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\dd}{\mathrm d}
\newcommand{\F}{\mathcal F}
\newcommand{\T}{\mathsf T}
\newcommand{\ii}{\mathrm i}
\newcommand{\B}{\mathrm B}
\newcommand{\verti}{\mathrm{vert}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\eps}{\varepsilon}
\title{\vspace{-2em}\bfseries\LARGE Joint secondary periods and their realization\\[3pt] on a fixed manifold}
\author{\href{https://orcid.org/0009-0003-4770-6289}{Nuutti Kuosa}}
\date{\small 28 December 2026}
\begin{document}
\maketitle

\begin{abstract}
For every $q\ge1$ we prove that the periods of the secondary
classes in $H^{2q+1}(WO_q;\mathbb{R})$ are jointly surjective on
integral cycles in the classifying space of transversely oriented
smooth foliations of codimension $q$.
A four-dimensional product test and the differences of
paired-root evaluations leave at most one direction undetected.
We compute the missing polynomial and vary its period by gluing over
hyperbolic manifolds of dimensions two, three and four.
In codimension five a calculation with a fixed metric connection
gives joint surjectivity of all eight relative periods on framed
spherical classes in degree eleven. The proof uses metric boundary
terms in dimensions two and four and two successive gluings over
surfaces. For a closed connected oriented $q$-manifold,
$2\le q\le5$, every vector of fiber-integrated periods occurs
on an integral cycle of the discrete group of orientation-preserving
diffeomorphisms supported in a fixed ball. In dimension five the
comparison from continuous to discrete cohomology is injective
on the eight-dimensional span of these classes in degree six.
For each $q\ge2$ all period vectors occur separately on
a fixed product of flat surface bundles with a circle or a
three-sphere. One may prescribe the homotopy class of the quotient
epimorphism. The oriented normal bundle is fixed and its highest
power of $p_1$ allowed by Bott vanishing,
$p_1^{\lfloor q/2\rfloor}$, is nonzero. The proof is independent of
the general framed variation assertion of Fuks. We also compute
the kernel of the relative-to-absolute map of truncated Weil
algebras. For $q\ge4$ its first nonzero degree above $2q$ is $2q+5$.
\end{abstract}

\section{Introduction}

Put $X_q=B\Gamma_q^{+,\infty}$, let $F_q$ be the homotopy fiber
of the normal map $X_q\to B\SO(q)$, and write
\[
 V_q=H^{2q+1}(WO_q;\R),\qquad d=2q+1 .
\]
We use the relative Weil algebra with transgressions of the
odd-indexed elementary polynomials. No extra Euler generator is
included. Write $\Delta$ for the universal characteristic homomorphism
and $\mathcal P_q(z)(P)=\langle\Delta(P),z\rangle$.

\begin{theorem}\label{period}
For each $q\ge1$ the evaluation map
\[
 \mathcal P_q:H_d(X_q;\Z)\longrightarrow V_q^*
\]
is onto. Every vector is obtained on a finite disjoint union of closed
oriented $d$-manifolds with smooth, transversely oriented foliations of
codimension $q$. In particular $\Delta$ is injective on $V_q$.
\end{theorem}

The target is the entire real dual, and the source has integral
coefficients. Real spanning alone would not suffice. Theorem~\ref{period}
concerns prescribed evaluations. It does not assert a splitting
of the period map or the existence of a divisible subgroup mapping
onto the dual. Compare \cite[Corollary 6.6]{Hu23}. The following realization uses one manifold even when the
target vector is arbitrarily large.

\begin{theorem}\label{fixed}
For each $q\ge2$ there are a closed connected oriented $d$-manifold
$M_q$ and an oriented rank-$q$ bundle $\nu_q$ on it admitting
an epimorphism $TM_q\to\nu_q$. Given any such epimorphism $\omega$
and any $v\in V_q^*$, there is a smooth transversely oriented foliation
on $M_q$ with period vector $v$ and an oriented identification of
its normal bundle with $\nu_q$ under which the quotient map is
homotopic to $\omega$ through epimorphisms.
For $q\ge3$ one can arrange $p_1(\nu_q)\ne0$ over $\R$.
\end{theorem}

The pair $(M_q,\nu_q)$ is fixed before $\omega$ and $v$ are chosen.
The construction of one epimorphism only proves that such a choice
exists. The underlying plane fields can therefore be kept
in one homotopy class. The realizations in Theorem~\ref{fixed}
are pointwise in $v$.
The proof in Proposition~\ref{productsource} separates the
spherical contributions and gives explicit product manifolds.
Appendix~\ref{fixproof} gives a second geometric proof on a
connected sum.
Corollary~\ref{maxpower} strengthens the normal bundle conclusion
to $p_1(\nu_q)^{\lfloor q/2\rfloor}\ne0$ for every $q\ge2$.
No continuous selection of foliations for all $v$ is asserted.
Smooth variation need not give a homotopy of classifying maps.
Corollary~\ref{criterion} characterizes realization with trivial
normal bundle in terms of spherical periods. In codimension five
we can satisfy this criterion.

\begin{theorem}\label{five}
Evaluation of the eight relative periods gives a surjection
\[
       \pi_{11}(F_5)\longrightarrow V_5^* .
\]
Every such vector occurs on $T^{11}$ with trivial oriented normal
bundle in any prescribed homotopy class of epimorphisms
$T(T^{11})\to\eps^5$.
\end{theorem}

On $S^{11}$ the objects here are framed Haefliger structures,
possibly singular. The torus carries regular foliations.
Theorem~\ref{five} concerns the eight-dimensional relative space
$V_5$ inside the ten-dimensional framed Weil cohomology
$H^{11}(W_5;\R)$. The two further framed classes corresponding
to $e_2^3,e_2e_4$ are outside its scope (Section~\ref{history}).
Corollary~\ref{twolines} reduces the spherical question to two
lines. We prove Theorem~\ref{five} by computing the entire image
modulo the five-dimensional space of paired-root differences.

Corollary~\ref{integrated} applies the spherical results in
dimensions two through five to flat bundles. For any closed
connected oriented five-manifold $M$, all eight integrated
classes can be tested simultaneously in degree six on the
discrete group of diffeomorphisms supported in a single ball.
In degree $2q+1$, for $2\le q\le5$, we show that both kernels
in Nariman's comparison \cite[Question 7.4]{NarVE} vanish.
We compute the continuous kernel using discrete periods,
independently of the section-space model.

\subsection*{Background and method}
Thurston's varying Godbillon--Vey number and the two independent
periods of Rasmussen give the starting cases
\cite{Thurston,Asuke,Ras,Hu85}. Morita \cite{Morita} used products to
obtain several varying coordinates and asked about the independent
variation of indecomposable classes. Heitsch \cite{Heitsch} and
Metoki \cite{Metoki} computed residues on repeated roots. We give
a direct calculation of the corresponding periods, then test the
annihilator of their differences by one product operation.
In weight $N=q+1$ the remaining dimension is zero for $4\mid N$
and one otherwise, for $q\ge3$. A multiplicative power series gives
both the missing polynomial and the gluing identity that detects it.

The codimension-four construction of \cite{Kuosa} gives the first
gluing step for Theorem~\ref{period}. We give the argument in a form that can be
iterated. The next step, in codimension five, requires a second
transgression because the cap polynomial can be nonzero on metric
connections. The higher steps then use only two lower-dimensional
caps. The framed results in degrees nine and twelve and the rank
comparison in \cite{Kuosa} are not needed in this induction.

Hurder \cite[Theorems 2.7 and 4.5]{Hu85} uses spherical invariants
on a prescribed manifold with a trivial subbundle. Hurder and
Lehmann \cite[Theorems 10 and 11]{HL} also realize selected
secondary periods on a fixed manifold. McMillan
\cite[Section 4.3 and Corollary 5.4]{McM} studies connected sums
and spherical detection for transversely framed structures.
For a single Godbillon--Vey number see Thurston's construction
as recorded by Mizutani \cite[Theorem 3]{Miz}. McMillan
\cite[Theorems 6.1--6.2 and Corollary 6.3]{McM} gives realizations
on fixed products and smooth Haefliger structures on $S^{2q+1}$
with any prescribed Godbillon--Vey number.
Our product test uses a normal bundle with nonzero first Pontryagin
class. We keep track of this bundle through the gluing and then
use Thurston's regularization theorem. Fuks \cite[Theorems 5.7 and 5.8]{Fuks}
stated more general results about framed injectivity and variation.
Section~\ref{history} explains the implications if the variation
assertion is assumed. The point here is an independent proof for
the indicated relative classes.

The formal passage from relative to framed classes has a precise
limitation. In Theorem~\ref{kernel} we show that its kernel is the
ideal generated by the positive-degree even-indexed polynomial
classes. In particular, passage to the framed model loses no classes in
degrees $2q+1$ through $2q+4$. Corollary~\ref{sharp} computes the
first possible kernel above these degrees and extends the
example of Nariman \cite[Remark 7.3]{NarVE} to every $q\ge4$.

\section{Polynomials and integral periods}\label{conv}
Throughout, $N=q+1$ and $d=2N-1$. For a real curvature matrix $F$ let $e_j(F)=[t^j]\det(I+tF)$, with
$e_0=1$ and out-of-range coefficients zero. We use unnormalized
curvature throughout. The weight of $e_j$ is $j$ and its degree
is $2j$. The algebra $WO_q$ has polynomial generators $e_1,\ldots,e_q$,
with polynomial weights above $q$ discarded. Its exterior generators
are $y_i$ of degree $2i-1$ with $\dd y_i=e_i$ for odd $i\le q$.

\begin{lemma}\label{kos}
$V_q$ identifies with the span of weight-$N$ monomials in
$e_1,\ldots,e_q$ containing at least one odd-indexed factor.
With $p$ the partition function,
\[
 \dim V_q=
 \begin{cases}
 p(N)-1& N\text{ odd},\\
 p(N)-p(N/2)& N\text{ even}.
 \end{cases}
\]
\end{lemma}
\begin{proof}
Before truncation this is the Koszul complex for a regular sequence.
The differential lowers exterior length by one, so the components
of a cocycle of different exterior lengths are separately closed.
A cochain in degree $2q+1$ with exterior length $r$ and polynomial
weight $w$ has $r$ odd and satisfies
\[
  w+\sum i=q+(r+1)/2 .
\]
For $r\ge3$ the polynomial weight after differentiating one letter
is at most $q+(r+1)/2-(r-1)^2\le q$, since the other $r-1$
indices are distinct positive odd integers. Such cycles therefore
lift to cycles and hence boundaries in the full complex. Their
primitives descend by projection. For $r=1$ the untruncated
differential has image exactly the indicated monomials and kernel
the boundaries. All such one-letter terms become closed upon
truncation. Thus $e_iD$ is represented by $y_iD$ for any allowed
choice of odd $i$. For odd $N$ only the part $(N)$ must be excluded.
For even $N$ the all-even partitions already include $(N)$.
\end{proof}

We follow the characteristic class construction of \cite{Bott,KT}.
For a weight-$N$ polynomial $P$ in this span use
$\T P=\int_{[0,1]}P(\widetilde F)$ along a path from a metric
connection to a Bott extension, with the path differential first.
The Bott partial connection is the bracket connection along leaves.
On the metric end every odd elementary polynomial vanishes.
At the Bott end each curvature entry belongs to the ideal of forms
vanishing on the leaves, so a product of $N$ entries vanishes.
To identify $\T(e_iD)$ with the usual representative, use the
closed form $e_i(\widetilde F_s)D(\widetilde F_t)$ on the product
with the triangle $0\le s\le t\le1$. The two curvature forms
come from the same connection path in the separate variables.
The diagonal gives $\T(e_iD)$. On $s=0$ the odd polynomial
vanishes, and on $t=1$ the integral along the increasing
$s$ direction gives $(\T e_i)D(F^{\B})$. Fiberwise Stokes thus
identifies the two forms modulo an exact form. Changing the
metric data uses a metric connection over the comparison cylinder.
Between two Bott extensions every affine interpolant extends the
same partial connection. The difference and $N-1$ curvature factors
thus give transverse degree at least $N$. These comparisons are
made on closed manifolds. On pieces with boundary we retain the
actual paths.

Let $G_q\subset V_q^*$ be the evaluations on the disjoint unions
in Theorem~\ref{period}. Changing the orientation of the source
changes the sign, so this is a group. If a smooth family over a
connected open parameter domain has differences spanning $W$, then
$W\subset G_q$. Indeed the velocities span $W$ by differentiation
and integration along paths. Select independent velocities on
separate copies, subtract the initial values on oppositely oriented
copies, and apply the inverse function theorem. A neighborhood of
zero in $W$ generates $W$. This argument also applies modulo any
vector subspace already contained in $G_q$.

\subsection*{Inputs and regularization}
We use Thurston's theorem \cite{Threg}. On a closed smooth
manifold $M$, $q\ge2$, let a map to $X_q$ have oriented normal
bundle identified with $\nu$, and let $\omega:TM\to\nu$ be an
epimorphism. We need a regular representative in the given
classifying homotopy class, with quotient epimorphism homotopic to
$\omega$ under an oriented normal identification.
This is the constant-rank formulation of
\cite[Theorem 1.2]{Meigniez}. We detail the identification of the
normal at the regular end. First take a smooth representative by
Haefliger's classification \cite[Section 2.1, p.~332]{EM}.
Equivalently, one can first realize the unaugmented class by
\cite[Theorem 0.11]{Gabai}, since a right inverse of $\omega$
supplies the required bundle monomorphism. Transport the normal
identification and orientation along the classifying homotopy.

Augment the representative by a right inverse of $\omega$.
Apply \cite[Theorem 2.2.1]{EM}. By the definition of \emph{strong}
concordance on p.~332, its augmentation deforms through
monomorphisms, relative to both ends, into the $TM$ summand of
$T(M\times I)$. This is part of the theorem's conclusion.
Trivialize the concordance normal in the interval direction
relative to the initial end. This transports the orientation and
gives a path $i_t:\nu\to TM$ of monomorphisms.
Write $\pi:TM\to TM/T\F$ for the final quotient. By the
definition of a regular augmentation \cite[p.~332]{EM},
$i_1$ splits the normal projection under the identification
at the regular end. Hence $a=\pi i_1$ identifies $\nu$ with
$TM/T\F$, with the transverse orientation transported along
the concordance. In particular $a^{-1}\pi$ is a left inverse
of $i_1$.
Set $b_0=\omega$ and $b_1=a^{-1}\pi$. Near each endpoint $j$,
$(b_j i_t)^{-1}b_j$ is a left inverse of $i_t$, on a uniform
collar by compactness. Interpolate with a metric left inverse
by a partition of unity, keeping the endpoints fixed. The left
inverse condition is affine, so this gives the required path
of epimorphisms.

For $q=1$ take Thurston's family \cite{Thurston} on $S^3$,
smooth in point and parameter, with nonconstant
$g(\lambda)=\int_{S^3}\T(e_1^2)$.
We use the smooth-family statement of
\cite[Theorem 2.3, p.~6]{Asuke}. Restrict to a compact interval with two
different values. Differences give an interval about zero, hence
$G_1=V_1^*$. For $q=2$ we use the epimorphism
$\pi_5(F_2)\to\R^2$ of \cite[Theorem 2.5]{Hu85}, based on
\cite{Ras}, also stated in \cite[Theorem 10.2]{Hu23}.
The coordinates are $e_1^3,e_1e_2$ up to an invertible normalization.
Here we use the group epimorphism. Already a nonempty open subset
in the image would suffice, since an open subgroup of $\R^2$
is all of $\R^2$.
Pull back by a degree-one map $T^5\to S^5$ and regularize with the
trivial normal bundle. This gives $G_2=V_2^*$ and Theorem~\ref{fixed}
for $q=2$. All even codimensions in our induction use this input.
No smooth parameter dependence of the codimension-two realization
is needed.

\section{Products and paired roots}\label{tests}

\subsection*{One four-dimensional factor}
Fix a flat oriented surface bundle $L^4$ over a closed oriented
surface with nonzero signature, as in
\cite[Theorem 1]{KM}. The normal bundle $Q$ of its horizontal
foliation is vertical. The splitting of $TL$ gives
$\langle p_1(Q),[L]\rangle=3\operatorname{sign}(L)\ne0$.
Consequently
\[
 c=\int_L e_2(F_Q^{\B})\ne0,\qquad
 \int_L e_1^2(F_Q^{\B})=0
\]
by metric comparison. This is the degree-four test in the product
method of Morita \cite[Proposition 1 and Section 3]{Morita}.
Morita used a Kodaira surface and Thurston's theorem. For the
flat bundle the horizontal foliation is given by the flat structure.
We only need existence of $L$. The argument in \cite[p.~2 of the
preprint]{KM} is nonconstructive in its final step.

For $q\ge3$ define a derivation on the stable polynomial ring by
$D e_j=e_{j-2}$ for $j\ge1$, taking $e_{-1}=0$. Write $\bar D$
for its restriction to $V_q$ followed by evaluation in rank $q-2$.
The image lies in $V_{q-2}$, since reducing an odd index by two
leaves an odd index or gives zero. Take the product with a
codimension-$(q-2)$ foliation representing $w\in G_{q-2}$.
Use paths pulled back from the factors. Moving the $L$ connection
first gives zero because the fixed second factor cannot supply its
odd top degree. Moving the second connection picks out weight two
on $L$. After integration this is $c$ times the coefficient of $T$
in the substitution $e_j\mapsto e_j+T e_{j-2}$.
Thus if $G_{q-2}=V_{q-2}^*$ we have
\[
 U=c\,\bar D^*(V_{q-2}^*)\subset G_q .
\]
A polynomial annihilating $U$ satisfies $DP=c'e_{N-2}$, since
in weight $N-2$ this is the only monomial lost in rank $N-3$.
For even $N$ we have $c'=0$ by the odd factor condition.

\subsection*{The paired-root evaluations}
We record the dependence found in the residue calculations of
Heitsch \cite[Section 5, Examples 1 and 2]{Heitsch} and
Metoki \cite[Theorem 3.1 and Remark 3.4]{Metoki}. See also
\cite[Remark 2.4]{Hu85} for the rational functions. The following direct
transgression proof also fixes the parameter domain and the
underlying manifolds.

\begin{lemma}\label{pair}
Let $N\ge3$ and put $k=\lfloor N/2\rfloor$. On a fixed closed oriented
$(2N-1)$-manifold there is a smooth family of regular
codimension-$(N-1)$ foliations whose period on $P\in V_{N-1}$
is, for positive $a_i$ and, when needed, $\rho$,
\[
 \begin{cases}
 C_B P(a_1,a_1,\ldots,a_k,a_k)/\prod a_i^2,&N=2k,\\[2pt]
 2C_B P(a_1,a_1,\ldots,a_k,a_k,0)/(\rho\prod a_i^2),&N=2k+1 .
 \end{cases}
\]
The arguments are the $N$ roots used in the stabilized rank-$N$
calculation below. The same nonzero $C_B$ works for all $P$
and parameters for fixed base data. The normal bundle can be
identified throughout with the vertical tangent of the fixed
hypersurface bundle.
\end{lemma}

\begin{proof}
Let $\tau$ be a horizontal foliation, $V$ a vertical field
preserving it, and $M$ a hypersurface transverse to $V$.
The distribution $TM\cap(T\tau+\R V)$ is integrable with normal
bundle $Q_\tau|_M/\langle\overline V\rangle$. Projection along
$V$ identifies this quotient with the vertical tangent of $M$.
Before taking the quotient use the partial connection
\[
 \nabla_{U+bV}\overline Y=\overline{[U,Y]+b[V,Y]},\qquad U\in T\tau .
\]
This is well defined modulo $T\tau$. Jacobi gives flatness on
pairs tangent to $\tau$ and on pairs $(U,V)$, which suffice by
tensoriality. The section $\overline V$ is leafwise parallel.
The term $-Y(b)V$ omitted from the full bracket vanishes on
the quotient, giving its Bott rule.

We may compute $\T P$ on this stabilized bundle. Split off
$\overline V$ with a trivial metric connection on the line. A
triangular extension of the partial connection with trivial line
connection exists by extending the off-diagonal term. A triangular
path has the same determinant polynomial as its quotient. Every
interpolant between extensions of this partial connection still
extends it. The difference and $N-1$ curvature entries therefore
lie in the transverse ideal, whose $N$th power vanishes on $M$.
This permits the use of any extension in the calculation.

\smallskip\noindent
\emph{Even weight.}
Let $B=\prod_{j=1}^k\Sigma_j$ be a product of closed oriented
hyperbolic surfaces. Choose lifts of the holonomies to
$\mathrm{SL}_2(\R)$, possible because the Euler numbers are even.
Let $E$ be the sum of the pulled back flat planes with flat
connection $\nabla^0$. Use the equivariant norm
$|X-\tau Y|^2/\operatorname{Im}\tau$ on the plane over a point
$\tau=u+\ii v$ of the upper half-plane. Its equivariance follows
from the fractional linear action. For
$g=\left(\begin{smallmatrix}a&b\\ c&d\end{smallmatrix}\right)$
acting on $(X,Y)^t$ and on $\tau$, one has
$X'-\tau'Y'=(X-\tau Y)/(c\tau+d)$ and
$\operatorname{Im}\tau'=\operatorname{Im}\tau/|c\tau+d|^2$.
In fiber coordinates $x_j$ set
\[
 A=\operatorname{diag}(a_1,a_1,\ldots,a_k,a_k),\quad
 \beta_0=\sum_j a_j^{-1}\langle x_j,\nabla^0x_j\rangle_j,\quad
 \beta=\beta_0/\|x\|^2 .
\]
The flat horizontal foliation and $V=Ax$ induce a regular
foliation on $M_0=S(E)$, since $V\|x\|^2>0$ there.
We have $\beta(V)=1$ and $\beta$ vanishes horizontally.
The vertical derivative of $V$ is $A$, so
$\nabla^0-A\beta$ extends the stated bracket rule. It need not
preserve the line spanned by $\overline V$ in transverse directions.
The preceding comparison with a triangular extension and the
metric comparison in Section~\ref{conv} therefore allow us to
compute the quotient period using this connection.
Move a metric connection from the base to $\nabla^0$ by a path
from the base, giving zero by dimension. The next path
$\nabla^0-tA\beta$ has curvature $-A(\dd t\wedge\beta+t\,\dd\beta)$.
It gives $(-1)^N P(A)\int_{M_0}\beta(\dd\beta)^{N-1}$.
With the boundary orientation,
\[
 \int_{M_0}\beta(\dd\beta)^{2k-1}
 =\int_{D(E)}(\dd\beta_0)^{2k}
 =\frac{\pi^k\prod_j\operatorname{Area}(\Sigma_j)}{\prod_j a_j^2}.
\]
Indeed at $\tau=\ii$ the two derivatives of the metric matrix
applied to $(X,Y)$ are $(-Y,-X)$ and $(-X,Y)$. The square of
the mixed differential of $\langle x,\nabla^0 x\rangle$ is
$2|x|^2\dd u\wedge\dd v\wedge\dd X\wedge\dd Y$ there.
Equivariance gives the area form everywhere. Each block must
occur twice, with multinomial coefficient $(2k)!/2^k$.
The unit ball moment of $\prod |x_j|^2$ is $\pi^k/(2k)!$
by the substitution $s_j=|x_j|^2$. Thus
$C_B=\pi^k\prod_j\operatorname{Area}(\Sigma_j)$ in this orientation,
independent of $P$ and of the parameters.

\smallskip\noindent
\emph{Odd weight.}
Add a circle $t\in\R/\Z$ to the base and a real coordinate $z$
to the fiber. Put $f(z)=\operatorname{sgn}(z)\exp(-1/z^2)$
off zero and $f(0)=0$. Write $c=c_\pm$ on the two open halves.
The products $cf,cf'$ extend smoothly by zero. Add the horizontal
field $H=\partial_t+cf\partial_z$ and take $V=Ax+f\partial_z$.
Then $[H,V]=0$. Choose a smooth even $p$ zero for $|z|\le2$,
with $p'>0$ for $z>2$ and $p(3)=1$. On
\[
 M=\{\|x\|^2+p(z)=1\}
\]
the defining function increases strictly along $V$.
This is a fixed sphere bundle by radial projection, with an
actual product $M_0\times(-2,2)\times S^1$ in the middle.
Take a smooth cutoff $\chi$ equal to one near zero and supported
in $(-1,1)$. Set
\[
 \alpha=\chi\beta+(1-\chi)(\dd z/f-c\,\dd t),
 \qquad\gamma=f'(\alpha+c\,\dd t).
\]
These forms are smooth, since division by $f$ takes place away
from zero and $\beta$ is used away from the poles. Their values
on $(V,H)$ are $(1,0)$ and $(f',cf')$, respectively.
The original horizontal lifts in the surface directions annihilate
$\alpha,\gamma$ and have flat vertical bracket connection. Together
with $V,H$ this checks all leafwise directions for the extension
$(\nabla^0-A\alpha)\oplus(\dd-\gamma)$.

Start with a metric connection from $B\times S^1$ and move to
$\nabla^0\oplus\dd$ along a path from that base. This contributes
zero since $2k+2<2N$. Move the plane blocks first with trivial
line connection.
For the subsequent line path put $B'=\beta+c\,\dd t$ on
$0<|z|<2$. There
\[
 \begin{aligned}
 \dd\alpha&=\chi\,\dd\beta+\chi'\dd z\wedge B',\\
 \gamma&=f'(\chi B'+(1-\chi)\dd z/f),\\
 \dd\gamma&=f'\chi\,\dd\beta+(f'\chi)'\dd z\wedge B'.
 \end{aligned}
\]
This includes $k=1$ and $N=3$, when $\dim M_0=3$.
Here $q=N-1$. Since $(\dd\beta)^q=0$ on $M_0$ of dimension $2q-1$,
every term $\gamma(\dd\alpha)^a(\dd\gamma)^b$ with $a+b=q$
vanishes. A surviving term would require $\dd z\wedge B'$,
which wedges to zero with $\gamma$. This extends by continuity,
and both curvatures vanish off the band. Only
$(-1)^NP(A,0)\int_M\alpha(\dd\alpha)^q$ remains. Orient $M$ on the
middle band by $\dd z,\dd t$ followed by the boundary orientation
of $M_0$. With this choice
\[
 \alpha(\dd\alpha)^q=c(\chi^q)'\dd z\wedge\dd t\wedge
                 \beta(\dd\beta)^{q-1}.
\]
The two halves give $c_--c_+$. The factor $(-1)^N$ reverses this
sign. Taking $c_\pm=\pm1/\rho$ proves the formula. Reflection
interchanges the two constants, explaining why equal choices
would give zero.
\end{proof}

Write $W$ for the span of the differences of this family.
By Section~\ref{conv}, $W\subset G_q$. An annihilator of $W$
has constant evaluation on the parameter domain. For odd $N$
variation of $\rho$ forces its numerator to vanish. For even $N$
the numerator may be a multiple of $\prod a_i^2$.

\section{The common annihilator}\label{ker}
In the stable ring let
\[
 E(t)=\sum_{j\ge0}e_j t^j,\qquad
 Z(t)=\sqrt{E(t)}=\sum_{j\ge0}z_j t^j,\qquad
 K_N=[t^N]Z(t)Z(\ii t).
\]
Here $\ii^2=-1$ and the square root has constant term one.
Only terms through weight $N$ are needed. We use $K_N$
also for its evaluation in a specified rank.

\begin{proposition}\label{ann}
For $q\ge3$ the annihilator of $U+W$ in $V_q$ is zero if
$4\mid N$. Otherwise it is the real line generated by
\[
 R_N=\begin{cases}
 K_N/(1+\ii^N)-e_N/2& N\text{ odd},\\
 K_N/\ii^k&N=2k\equiv2\pmod4 .
 \end{cases}
\]
The displayed expressions have no $e_N$ term after expansion.
\end{proposition}
\begin{proof}
The $z_j$ form triangular coordinates since $z_j=e_j/2$ plus
terms of lower index. We have $DE=t^2 E$, hence $2Dz_j=z_{j-2}$
and $DK_N=0$. Given an annihilator $P$, put $Q=P-c'e_N$
with $c'$ from Section~\ref{tests}. Then $DQ=0$. This correction
vanishes on the odd-weight paired roots because of the zero root,
and in even weight $c'=0$.

On those roots $Z(t)=\prod(1+a_it)$, so $z_1,\ldots,z_k$ are
independent coordinates on an open set (take distinct positive
roots) and $z_j=0$ for $j>k$. At most one factor of index above
$k$ can occur in weight $N$. Put $m=N-k-1$. The constant-period
condition now reads
\[
 Q=Cz_k^2+\sum_{j=0}^m z_{N-j}A_j(z_1,\ldots,z_k),\qquad
 \operatorname{wt}(A_j)=j,
\]
with $C=0$ for odd $N$. The component of $2DQ=0$ without
indices above $k$ is
\[
 z_{k-1}A_m+z_k A_{m-1}+2Cz_kz_{k-2}=0.
\]
If $N=2k+1$, coprimality and weight give $A_k=d'z_k$ and
$A_{k-1}=-d'z_{k-1}$. If $N=2k$, then $z_k$ divides
$A_{k-1}$, so $A_{k-1}=0$ and $A_{k-2}=-2Cz_{k-2}$.
The remaining coefficients follow from the high-index part
$A_{j-2}=-2DA_j$ for $2\le j\le m$. Thus there is at most
one dimension. If $4\mid N$, $k$ is even. Set the odd-indexed
$z_j$ and those with $j>k$ to zero. Then the odd $e_j$ vanish,
so $Q=P$ vanishes and $C=0$.

For the converse, $\overline{K_N}=(-\ii)^N K_N$, giving the
indicated real normalizations. In odd weight the stable
$e_N$ coefficient of $K_N$ is $(1+\ii^N)/2$.
Thus $DR_N=-e_{N-2}/2$, lost in rank $N-3$. The paired value
is zero. Also $K_N\ne0$ by its $z_N$ coefficient, and it cannot
be a nonzero multiple of $e_N$ since $DK_N=0$.
In weight $2k\equiv2\bmod4$ the $e_N$ coefficient vanishes
and the low-index term of $K_N$ is $\ii^k z_k^2$. If the odd
$e_j$ vanish, $E(t)E(\ii t)$ is invariant under $t\mapsto\ii t$,
as is its square root. Hence $R_N$ has no purely even monomial.
Its normalized paired evaluation is constant. These facts give
nonzero elements of the stated annihilators.
\end{proof}

For example, $R_6=\ii K_6=z_3^2-2z_1z_5$. Its value on the
paired roots divided by $(a_1a_2a_3)^2$ is one. It is the
\emph{differences} that fail to detect this direction.

\section{A multiplicative gluing identity}\label{glue}
Let $A=a+1$, $B=b+1$, $N=A+B$, with $A\ge2$, $b=1,2,3$ and
$4\nmid A$, $4\nmid N$. Take a smooth family $\F_\lambda$ of
transversely oriented codimension-$a$ foliations on a fixed closed
oriented $M^{2A-1}$ over a compact interval with base parameter
$\lambda_0$. Use a transverse orientation of the whole family.
Write $g_A(\lambda)=\int_M\T K_A$. These complex periods are
fixed multiples of real periods in the indicated ranks.
We extend the double of \cite{Kuosa}.

\subsection*{The disk and its collar}
Here $B$ denotes a dimension. Take a closed connected oriented
hyperbolic $B$-manifold $H=\Lambda\backslash G/K$, where
$G=\SO_0(B,1)$ and $K=\SO(B)$. Use a closed hyperbolic surface
for $B=2$ and \cite[Theorem 1.1]{BT} for $B=3,4$, passing to
the orientation cover if necessary.
The suspension of the ideal boundary action is $\beta$ on
$Y=S(TH)$. We require a codimension-$B$ suspension $\xi$ on
$X=D(TH)$ with precisely this suspension at constant levels
throughout a boundary collar.

Use the radial change in the proof of \cite[Theorem 1]{Parkhe},
following \cite{Tsuboi}. In inward collar coordinates the conformal
ball action is $(u,r)\mapsto(U_\gamma(u,r),r a_\gamma(u,r))$
with $a_\gamma>0$. Both functions are smooth jointly in
$(\gamma,u,r)$. Indeed, if $R_\gamma$ is the radial component,
then $a_\gamma(u,r)=\int_0^1\partial_r R_\gamma(u,tr)\,\dd t$,
positive at the boundary since the action is by diffeomorphisms.
In the interior conjugate near the boundary by
$r=r(s)=\exp(-\exp(1/s))$ for $s>0$, interpolating with positive
derivative in the interior and leaving the center unchanged. Taking logarithms
twice gives
\[
 s'=\frac{s}{1+s\log(1-e^{-1/s}\log a_\gamma(u,r(s)))} .
\]
Locally uniformly in $\gamma$, compactness of the boundary bounds
$a_\gamma$ above and away from zero on a sufficiently small collar.
Both radii lie in that collar for small $s$, and the logarithm has
positive argument. With $\phi(s)=e^{-1/s}$ for $s>0$, extended by
zero, both $\phi$ and $r=\phi\circ\phi$ are flat at zero.
It follows by smooth composition and the factorization of a smooth
difference by its increment that $s'-s$ and
$U_\gamma(u,r(s))-U_\gamma(u,0)$ are flat there, including mixed
derivatives in $u,\gamma$. Indeed the first difference has
a smooth factor $\phi(s)$ and the second a smooth factor $r(s)$,
with smooth cofactors also in the group variable.
Extend to $-2<s\le0$ by
$(u,s)\mapsto(U_\gamma(u,0),s)$ and cut at $s=-1$.
The two invariant regions satisfy the group law separately and the
common boundary action agrees. The construction for the inverse
gives smooth diffeomorphisms.

The modified disk $D$ still has the standard rotation action of
$K$. Indeed, a radial identification with a round disk can use a
linear radius near the center and an affine collar radius at the
new boundary, with positive derivative in between. The smooth map
\[
 (\Lambda\backslash G)\times_K D\longrightarrow
 \Lambda\backslash((G/K)\times D),\qquad
 [g,v]\longmapsto[gK,gv]
\]
has inverse given locally by $g^{-1}$ on the fiber. This identifies
$X$ with the disk bundle and $Q_\xi$ with its vertical tangent,
hence with $\pi^*TH$. Give $Y$ the boundary orientation.
At the boundary the radial line and its orthogonal complement
correspond to the collar line and the vertical tangent of $Y$.
Constant changes of scale do not change the split connection.

\begin{proposition}\label{double}
There is a smooth family on the closed oriented double
\[
 (M\times X)_+\ \cup\ (M\times[0,1]\times Y)\
 \cup\ -(M\times X)_-
\]
of codimension $q=A+B-1$ with
\[
 \int\T K_N=\big(g_A(\lambda)-g_A(\lambda_0)\big)I_b,\qquad
 I_b=\int_X K_B(F_\xi^\B).
\]
The Bott connection on $X$ has the fixed split collar value
specified below.
\end{proposition}
\begin{proof}
Give the caps the respective products $\F_\lambda\times\xi$ and
$\F_{\lambda_0}\times\xi$. On $W_0=M\times[0,1]$ use the leaves
of $\F_{(1-\chi(r))\lambda+\chi(r)\lambda_0}$ on each slice,
with $\chi$ zero near $0$, one near $1$ and valued in $[0,1]$.
Take their product with $\beta$. The distribution has no
$r$-component, so the bracket is computed within a slice.
The product collars give the same smooth germs. Since $\dim M$
is odd, the first cap has boundary $-M\times Y$ and the second
has boundary $M\times Y$. For the band in the order $M,[0,1],Y$
the boundary signs at $0,1$ are respectively $+,-$, as required. Orient the normal of $\beta$ so
that the outward radial line followed by this normal gives the
normal orientation of $\xi$ on the first cap.
The band coordinate runs outward
on the first cap and inward on the second. Reverse the transverse
orientation of $\xi$ on the second cap so that both identifications
of the collar line preserve the total transverse orientation.
This leaves the periods unchanged since the classes of $WO_q$
are independent of transverse orientation.

Fix metric and Bott connections on $Y$ as in Section~\ref{caps}.
On $X$ take the trivial connection on the collar line in direct
sum with these boundary data. Extend first the metric and then
the compatible metric connection and Bott extension on $X$.
Use the same pair on both copies of $X$. Choose the data on $W_0$
to agree on its end collars with the corresponding data on $M$
plus a trivial line. This is possible by partitions of unity on
the individual factors, since the partial connections are prescribed
and agree on the collars. In the interior of $W_0$ the Bott
extension may mix the slice normal and the line.

On the \emph{whole} of each product use direct sums pulled back
from its two factors. First move the connection on $X$, respectively
$Y$, then the connection on $M$, respectively $W_0$, from metric
to Bott. Both stages agree in the end splitting
$Q_{\F}\oplus\R\oplus Q_\beta$ and use a common reparametrization
constant near the break. This is a single global path.

The series $Z(t)Z(\ii t)$ is multiplicative for direct sums by
the determinant formula and uniqueness of the normalized square root.
On the caps the first stage cannot supply the odd top degree of $M$.
On the cylinder this stage requires $K_A$ on the stationary metric
block of dimension $2A$, zero since $4\nmid A$. In the second
stage the stationary $Y$ block cannot supply its odd top degree.
Only the second stage on the caps survives. With the parameter
differential first this is precisely the difference in the formula.
No exact term has been discarded separately on a manifold with boundary.
\end{proof}

\section{Boundary integrals and completion of the induction}\label{caps}
On $Y=\Lambda\backslash\SO_0(b+1,1)/\SO(b)$ write the
Maurer--Cartan form in an orthonormal model as
\[
 \begin{pmatrix}A_0&a&v\\-a^t&0&h\\v^t&h&0\end{pmatrix}.
\]
Here $a,v$ are columns of $b$ one-forms, and multiplication of forms
includes wedge products in the indicated order. Set
\[
 x=(a+v)/\sqrt2,\quad y=(v-a)/\sqrt2,\quad
 \mu=\dd h=\sum_j a_j\wedge v_j=\sum_j x_j\wedge y_j,\quad
 D_0=vv^t-aa^t .
\]
The invariant top form $h\wedge\mu^b$ is nowhere zero by the
coframe in a local section, so $J_b=\int_Yh\wedge\mu^b\ne0$.
The stabilizer of the forward null ray has $x=0$, so $x$ is
a transverse coframe. This is the homogeneous boundary foliation
of \cite[Section 3, (3.1)--(3.2)]{Yamato}. The condition there on
the last two columns gives $a+v=0$ at the identity. We also need
the cap integrals for a specified metric path. By Maurer--Cartan,
\[
 \dd x=-(A_0-hI)x,\qquad \dd A_0+A_0^2=-D_0 .
\]
The first formula evaluated on a leafwise vector gives the Bott
rule. Thus $A_0$ is metric and $A_0-hI$ is Bott for $\beta$.
On vertical vectors $v=h=0$ and $x=a/\sqrt2$. This constant
scale does not affect either connection. Adjoin a trivial line.
Along $A_0-thI$ the curvature on the first block is
$-D_0-uI$ with $u=t\mu+\dd t\wedge h$.

\begin{lemma}\label{I}
With these choices,
\[
 I_1=\tfrac{\ii}{4}J_1,\qquad I_2=(1-\ii)J_2,\qquad
 I_3=\tfrac{13}{32}J_3 .
\]
\end{lemma}
\begin{proof}
For $b=2,3$ the principal two-row minors give $e_2(-D_0)=\mu^2$.
Indeed each off-diagonal entry squared contributes
$2x_i\wedge y_i\wedge x_j\wedge y_j$ for $i<j$.
A homogeneous polynomial $L(u,\mu)$ of degree $b+1$ contributes
$(L(1,1)-L(0,1))J_b$ to the path integral, by integrating the
coefficient of $\dd t$.
The first polynomials needed are
\[
 K_2=\tfrac{\ii}{4}e_1^2,\qquad
 K_3=(1-\ii)(e_3/2-e_1e_2/2+e_1^3/8).
\]
They vanish on a metric connection, so Stokes on $X$ permits
the split metric boundary value directly. For $b=1$ use
$e_1=-u$. For $b=2$ use $(e_1,e_2,e_3)=(-2u,u^2+\mu^2,0)$.
The endpoint differences give the first two formulas.

For $b=3$ we have
\[
 K_4=e_4-\tfrac12e_1e_3-\tfrac12e_2^2
       +\tfrac12e_1^2e_2-\tfrac{3}{32}e_1^4 .
\]
This need not vanish on a metric connection. To compute the
fixed Bott integral separately use the pullback of the
Levi--Civita connection on $TH$ as reference on $X$.
Its eight-form vanishes by base dimension. Stokes reduces
the integral to a path on $Y$ from this full connection
to the split metric one and then to the Bott endpoint.
The boundary path may be extended over $X$ by a collar.
This does not change the path used on the double.

The first segment, traversed from $s=1$ to $s=0$, is
\[
 \theta_s=\begin{pmatrix} A_0&sa\\-sa^t&0\end{pmatrix}.
\]
The value at one is the full connection because the compact
block of the hyperbolic frame connection is Levi--Civita.
Its curvature along the path has upper left block
$B_s=(1-s^2)aa^t-vv^t$ and final column above the diagonal
$w=\dd s\wedge a-sv\wedge h$. The principal minors and
the squared Pfaffian give
\[
 \begin{aligned}
 e_2&=(1-s^2)\mu^2-2s\,\dd s\wedge h\wedge\mu,\\
 e_4&=\big((B_s)_{12}w_3-(B_s)_{13}w_2+(B_s)_{23}w_1\big)^2\\
    &=e_2^2=-4s(1-s^2)\,\dd s\wedge h\wedge\mu^3 .
 \end{aligned}
\]
For the last equality write $A=a_1a_2a_3$, $V=v_1v_2v_3$ and
use cyclic sums $C=\sum_{\rm cyc}a_i a_j v_k$,
$D=\sum_{\rm cyc}v_i v_j a_k$. With $\ell=1-s^2$ the Pfaffian is
$\dd s(3\ell A-D)+s h(\ell C-3V)$.
Here $AV=-\mu^3/6$, $DC=-\mu^3/2$ and $AC=DV=0$.
The mixed product gives the displayed eight-form, and forms
without $\dd s$ vanish by dimension. Thus $e_4-e_2^2/2$
contributes $J_3/2$ in the indicated direction.

On the second segment $t$ runs from zero to one and
\[
 (e_1,e_2,e_3,e_4)=(-3u,3u^2+\mu^2,-u^3-u\mu^2,0).
\]
The difference $K_4(-3,4,-2,0)-K_4(0,1,0,0)$ is $-3/32$.
Hence $I_3=(1/2-3/32)J_3$ as claimed.
\end{proof}

\subsection*{Proof of Theorem~\ref{period}}
Start the gluing with $A=2$ and $\int\T K_2=\ii g/4$.
When $4\nmid N$ the class $K_N$ in rank $N-1$ is a nonzero
scalar multiple of $R_N$. The following choices give a varying
period on this direction by Proposition~\ref{double} and
Lemma~\ref{I}.
\[
 \begin{array}{c|c|c}
 N&A&b\\\hline
 5&2&2\\
 6&2&3\\
 N\ge7\text{ odd}&N-2&1\\
 N\ge10,\ N\equiv2\pmod4&N-3&2
 \end{array}
\]
The odd rows iterate from five. The last row uses an odd weight
already obtained. Every iteration is a smooth family over the same
interval, with fixed collars. In weight five
\[
 R_5=-P_*/8,\qquad
 P_*=(4e_2-e_1^2)(e_3-e_1e_2/2+e_1^3/8).
\]
This recovers $\int\T P_*=-2J_2(g(\lambda)-g(\lambda_0))$
as in \cite{Kuosa}. In weight six the real polynomial
$-\ii K_6=-R_6$ satisfies
\[
 \boxed{\displaystyle
 \int\T(-\ii K_6)=\tfrac{13}{128}J_3\big(g(\lambda)-g(\lambda_0)\big).}
\]

Now induct on $q$ from the cases one and two. The induction gives
$U+W\subset G_q$. If $4\mid N$ this is the full space.
Otherwise the quotient by $U+W$ has dimension one. The differences
of the glued family project onto a neighborhood of zero in this
quotient and therefore generate it. Thus $G_q=V_q^*$ in all cases.
The images of the fundamental classes give integral cycles.
\hfill$\square$

For a splitting $q=q_1+\cdots+q_j$ into positive integers,
$j\ge2$, use Morita's Cartan map
$H^*(WO_q)\to\bigotimes_i H^*(WO_{q_i})$
\cite[Section 2, Proposition 1]{Morita}, transported by the Newton
identities. This includes his rule for transgressions with index
exceeding the rank of a factor. The map computes restriction of
characteristic classes to product foliations.
Independent local variation on a subspace $S$ means that the
restricted period map of one smooth family has surjective
derivative to $S^*$ at some parameter.

\begin{corollary}\label{mor}
For $q\ge3$ the subspace of $V_q$ annihilated by all such
positive-codimension product maps admits independent local variation
on a fixed finite disjoint union.
\end{corollary}
\begin{proof}
This is the indecomposability condition of \cite[Remark 3, p.~259]{Morita}.
Such classes annihilate $U$. The differences of paired-root
evaluations and, when needed, the one glued family therefore separate
this subspace. Apply the velocity argument of Section~\ref{conv}
to the restrictions. Choose a basis of velocities and vary the corresponding
parameters on separate components. The derivative is then onto.
\end{proof}
We do not identify this subspace with the kernel of the single
product test, or address Morita's separate question about all
primary classes.

\section{Normal bundles of the period families}\label{normal}
We isolate the bundle calculation used in both proofs of
Theorem~\ref{fixed}. Write $\eps^j$ for a trivial real bundle of
rank $j$. A bundle is stably flat here if its direct sum with
some trivial bundle admits a flat connection.

\begin{lemma}\label{stableflat}
The paired-root families of Lemma~\ref{pair} have stably flat
normal bundles. The double of Section~\ref{glue} preserves
stable flatness, so this holds for all the iterated doubles in
Section~\ref{caps}.
For each iterated double on $S^3\times Z'$ the oriented normal
over the whole parameter interval is pulled back from $Z'$.
\end{lemma}
\begin{proof}
Let $\widehat X$ be the double of the disk bundle with the intervening
band inserted. It is the sphere bundle $S(\eps^1\oplus TH)$ over
$H$. Indeed, on the model fiber take two hemispheres and a latitude
band, using a rotation-equivariant radial parametrization on each
cap that agrees with latitude on a collar. Denote the vertical tangent by
$T_{\verti}\widehat X$. The horizontal planes of $\xi$ on the two
caps and those of $\beta$ at constant latitude in the band
give a smooth complement $\mathcal H$ to $T_{\verti}\widehat X$.

Let $\mathcal Q$ over $M\times I$ be the quotient of the pullback
of $TM$ by the family of leaf planes. For the double let
$\ell:\widehat X\to I$ be the parameter on each cap, interpolated
on the band as in Proposition~\ref{double}. It is constant along
$\mathcal H$. At $(m,u)$ the leaf plane is exactly
\[
 T_m\F_{\ell(u)}\oplus\mathcal H_u.
\]
There is no derivative of the interpolation parameter in this
plane. Consequently its quotient bundle is
\[
 \Phi^*\mathcal Q\oplus\pr_2^*T_{\verti}\widehat X,\qquad
 \Phi(m,u)=(m,\ell(u)).
\]
We need this splitting over the entire family. Write $\lambda$ for
the external parameter, so the first summand over the product with
$I$ is the pullback by
$(m,u,\lambda)\mapsto(m,\ell_\lambda(u))$. This map is smooth
across the seams by the constant end cutoffs. The second summand
is pulled back from $\widehat X$. Orient the sphere fibers as
boundaries in $\R\oplus TH$, with the first disk at the north
pole. At the two poles the outward normals are opposite unit
vectors of the first summand. Thus the vertical orientation
agrees with that of $TH$ on the first disk and is reversed on
the second, exactly as in Section~\ref{glue}. The splitting is
therefore an oriented isomorphism.

Inductively the input on $M=S^3\times Z'$ has its family quotient
$\mathcal Q$ over $S^3\times Z'\times I$ pulled back from a single
oriented bundle on $Z'$. This holds initially because the oriented
normal line over $S^3\times I$ is trivial. The displayed splitting
then proves the assertion for the new family with $Z'$ replaced by
$Z'\times\widehat X$. In particular the normal of any member is
unchanged up to oriented isomorphism under pullback by
$g\times\mathrm{id}$ for any self-map $g$ of the $S^3$ factor.

The normal of Lemma~\ref{pair} becomes a pullback of a flat
bundle on adding a line, as in \cite[p.~117]{Hu85}. Indeed the vertical tangent of the
sphere bundle plus its radial line pulls back the sum of the
flat planes, with an extra trivial line in odd weight.
For any input family, $\mathcal Q$ is pulled back up to isomorphism
from its restriction at one parameter since $I$ is contractible.
Thus the first summand is stably flat whenever the input normal is.
On each new factor the vertical tangent of
$S(\eps^1\oplus TH)$ plus a line pulls back $\eps^1\oplus TH$,
which is flat by the hyperboloid model and the Lorentz
representation. Hence doubling preserves stable flatness, starting
in Section~\ref{caps} with the trivial normal line.
\end{proof}

\section{Spherical periods and realization on fixed products}\label{surj}

We first give the integral comparison in low codimension.
In general, the test using $L$ has nonzero real $p_1$, so its
classifying maps cannot lift to $F_q$. The other two families
have torsion Pontryagin classes by Lemma~\ref{stableflat}.
We will use this distinction to prove Theorem~\ref{fixed}.

\begin{lemma}\label{multiple}
For $q\ge2$ the image of $\pi_d(F_q)\to H_d(F_q;\Z)$ contains
$m_q H_d(F_q;\Z)$, where
$m_q=\prod_{s=2}^{q-1}\exp(\pi_{s-1}^S)$, with the empty product
and the exponent of the trivial group both taken to be one.
\end{lemma}
\begin{proof}
By Mather--Thurston
connectivity \cite[Theorem 3.3]{Hu23}, $F_q$ is $(q+1)$-connected.
Freudenthal identifies $\pi_d(F_q)$ with reduced stable homotopy
in this degree. In the reduced stable homotopy spectral sequence
\[
 E^2_{a,b}=\widetilde H_a(F_q;\pi_b^S)
 \ \Longrightarrow\ \widetilde\pi^S_{a+b}(F_q)
\]
there are no incoming differentials at $(d,0)$. An outgoing
$d_s$ can be nonzero only for $2\le s\le q-1$, by connectivity.
Its target is killed by the exponent of the finite stable stem
$\pi_{s-1}^S$. Thus $m_q$ carries the entire integral homology
group into $E^\infty_{d,0}$, the image of the Hurewicz map. The
filtration is finite in this degree. For $q\ge3$ this is also
Arlettaz's cokernel bound \cite[Corollary 4.4]{Arl}, since
$b=q+2$ and $n=2q+1$ give $b+1<n<2(b-1)$. In particular
$q=3$ gives $m_3=2$. For all $q\ge2$ one can apply
\cite[Theorem 1.2]{Mathew} in degree $q-1$ to the connective
spectrum $\Sigma^{-(q+2)}\Sigma^\infty F_q$, using the reduced
suspension spectrum.
\end{proof}

\begin{corollary}\label{small}
For $2\le q\le4$ the periods of $V_q$ on $\pi_d(F_q)$ are jointly
onto. They can be realized on $T^d$ with trivial normal bundle.
For $q=3,4$ one can instead take $S^4\times S^{2q-3}$ in
Theorem~\ref{fixed} with $p_1(\nu_q)\ne0$.
\end{corollary}
\begin{proof}
For the history in these three codimensions see
Section~\ref{history}. Compare the spherical criterion in
\cite[Proposition 1.6 and Remark 1.8]{Hu85}. Put $B=B\SO(q)$.
In the integral Serre spectral sequence of $F_q\to X_q\to B$,
the terms of total degree $d$ in positive base degrees are
$H_d(B;\Z)$ and possibly
$H_a(B;H_{d-a}(F_q;\Z))$ for $1\le a\le q-1$.
Indeed the columns $q\le a\le d-1$ vanish by
$H_j(F_q;\Z)=0$ for $1\le j\le q+1$.
The group $H_d(B;\Z)$ is finite. For $q\le4$, the positive integral homology
of $B$ through degree $q-1$ is finite, by finite type and the
rational cohomology of $B$. The universal coefficient theorem
therefore bounds the exponents of the latter terms independently
of the fiber groups ($H_0(B;\Z)$ is free).
The edge image from $H_d(F_q;\Z)$ thus contains $cH_d(X_q;\Z)$
for one positive integer $c$, by finite filtration. Apply
Theorem~\ref{period} to $v/(cm_q)$ and then Lemma~\ref{multiple}
to a lift of the cycle multiplied by $c$. A degree-one collapse
from the torus and regularization give the torus assertion.

For $q=3,4$ take on $S^4$ the adjoint real three-plane bundle of
the quaternionic Hopf line $H$, plus $q-3$ trivial lines. Its
$p_1=-4c_2(H)$ is nonzero, by the roots $0,2x,-2x$ of the
complexified adjoint for roots $x,-x$ of $H$. Its classifying
map lifts to $X_q$ by connectivity. Pull back to
$M=S^4\times S^{2q-3}$. Pinch a ball to add any spherical
class from $F_q$ via $M\to M\vee S^d$. The initial classifying map factors
through $S^4$ and contributes zero periods. The added class
leaves the normal unchanged. Write $TS^{2q-3}=\eps^1\oplus E$ using a unit field on the odd
sphere. Then $TS^4\oplus\eps^1$ and $E\oplus\eps^2$ are trivial.
Thus $M$ is parallelizable. The normal embeds in $\eps^d$ already on $S^4$ since
the Stiefel manifold of $q$-frames in $\R^d$ is $q$-connected.
Orthogonal projection gives an epimorphism from $TM\cong\eps^d$.
Apply Section~\ref{conv} with any epimorphism.
\end{proof}

For $q\ge5$ this argument no longer bounds the exponent in column
four, since $H_4(B\SO(q);\Z)$ has positive rank. For $q=5$ the
only term in positive base degree without such a bound is
$H_4(B\SO(5);H_7(F_5;\Z))$. A finite exponent for
$H_7(F_5;\Z)\cong\pi_7(F_5)$ would suffice here. The proof of
Theorem~\ref{five} below bypasses this issue by choosing the
cycles. The degree-$2q+1$ results alone do not prove injectivity
in all degrees.

\begin{corollary}\label{hurder}
For $r\ge2$ the relative characteristic map
\[
 H^{2q+1}(WO_q;\R)\longrightarrow H^{2q+1}(B\Gamma_q^r;\R)
\]
is injective. In this degree the joint periods on integral cycles
are onto also without a transverse orientation requirement.
\end{corollary}
\begin{proof}
Forget transverse orientation and lower regularity on the smooth
examples in Theorem~\ref{period}. The same Bott data compute the
same periods by naturality \cite[Theorem 6.4]{Survey}. Equivalently,
push their integral cycles forward along $X_q\to B\Gamma_q^r$.
Their evaluations exhaust the dual, proving both claims.
\end{proof}
This gives the degree-$2q+1$ relative part of
\cite[Conjecture 6.5]{Survey}. The framed map is a separate
question. Also $H^{2q+1}(WO_{q+1})=0$ by the untruncated
differential argument of Lemma~\ref{kos}, so the classes tested
here do not come from stabilization. This distinguishes the
present question from the one on rigid classes in
\cite[Problem F.5.6]{List}. See also \cite{Hu24}.

\subsection*{Spherical contributions and an explicit product}

Let $S_q$ be the image of $\pi_d(F_q)$ under period evaluation.
We use only the additive group structure of $S_q$.
Recall that $U=c\,\bar D^*(V_{q-2}^*)$ for $q\ge3$.
Hurder \cite[Proposition 1.6]{Hu85} detects individual classes
on spheres under a condition on the normal map. The proof of
his Corollary~1.7 lifts a multiple to the fiber, and Remark~1.8
describes a common auxiliary space for a family on a fixed source.
We give an integral bound depending only on the codimension
and a common annihilator of the low Pontryagin classes.
Both the source and the normal bundle may vary.
For the fixed-source argument with a framed normal bundle
see \cite[Remark 5.5]{Hu81Top} and \cite[Theorem 7.1]{Hu23}.

\begin{lemma}\label{uniform}
Fix $q\ge2$ and an integer $m>0$. There is an integer $b>0$,
depending only on $q,m$, with the following property.
Let $Y$ have CW type and let $f:Y\to X_q$ have normal bundle $\nu$ satisfying
$m p_i(\nu)=0$ integrally for $0<4i<q$. For every
$z\in H_d(Y;\Z)$, the class $b f_*z$ lies in the image of
\[
 \pi_d(F_q)\longrightarrow H_d(F_q;\Z)\longrightarrow H_d(X_q;\Z).
\]
\end{lemma}

\begin{proof}
Replace $B=B\SO(q)$ by the homotopy fiber $B_m$ of
\[
  B\longrightarrow\prod_{0<4i<q}K(\Z,4i),\qquad (m p_i)_i,
\]
and pull back $X_q$ homotopically to $X_{q,m}$ over $B_m$.
The given map lifts to $X_{q,m}$ by the vanishing assumption.
The space $B_m$ is simply connected and has finitely generated
integral homology in each degree, by the fibration over $B$
with fiber $\prod K(\Z,4i-1)$.

Rationally, the cohomology of $B_m$ is that of $B$ modulo
the indicated $p_i$. Take the homotopy fibers one at a time,
in increasing order of $i$. At each step the rational Serre
sequence has just two rows. The exterior generator of
$K(\Z,4i-1)$ transgresses to $m p_i$ by naturality from the path
fibration. This is a polynomial variable up to a unit modulo
the preceding relations. Multiplication by it is injective, so
only the base row survives, with that one new relation.
For $q\le4$ the list is empty and $B_m=B$. For even $q$ the Euler generator
has degree $q$ and is unaffected. In particular $H_d(B_m;\Z)$
and $H_a(B_m;\Z)$ for $0<a<q$ are finite.

Apply the integral Serre argument of Corollary~\ref{small}
to $F_q\to X_{q,m}\to B_m$. The column $a=q$ in total degree
$d$ is zero since $(q+1)$-connectivity gives $H_{q+1}(F_q)=0$.
Put $t_0=1$ and let $t_a$ denote the exponent of $H_a(B_m;\Z)$
for $0<a<q$ and $a=d$. In columns $1\le a\le q-1$ the universal
coefficient sequence gives the bound $t_a t_{a-1}$ for the
exponent, regardless of the fiber homology. Successively
annihilating the positive filtration quotients, applying
Lemma~\ref{multiple} and projecting to $X_q$ gives the common
multiplier
\[
 b=m_q t_d \prod_{a=1}^{q-1} t_a t_{a-1} .
\]
\end{proof}

\begin{proposition}\label{productsource}
For $q\ge3$ one has $V_q^*=S_q+U$. In Theorem~\ref{fixed}
one can take the following products, using the same $L,Q$
as in Section~\ref{tests} and writing $Q_j$ for pullbacks
from the separate factors:
\[
\begin{array}{c|c|c}
 q&M_q&\nu_q\\\hline
 2r+1&L^r\times S^3&\bigoplus_{j=1}^r Q_j\oplus\eps^1\\
 2r+2&L^r\times T^5&\bigoplus_{j=1}^r Q_j\oplus\eps^2 .
\end{array}
\]
The even formula includes $q=2$.
\end{proposition}
\begin{proof}
By Lemma~\ref{stableflat} and Chern--Weil theory, all positive
Pontryagin classes of the paired-root and glued normals are torsion.
For fixed $q$ only finitely many compact manifolds
occur. The exponents of the torsion in their integral cohomology
give a single $m$ for both types of tests, uniform in all parameters.

By Lemma~\ref{uniform}, $b$ times the period vector of every
member of either family belongs to $S_q$. Sums of paired-root
differences contain a neighborhood of zero in $W$ by
Section~\ref{conv}. Multiplying this neighborhood by $b$ gives
another such neighborhood, now in $S_q$. Hence $W\subset S_q$.
If $4\nmid N$, the multiplied glued differences project onto
a neighborhood of zero in the line $V_q^*/(U+W)$. The image of
$S_q$ therefore contains that entire line by additivity.
If $4\mid N$ the quotient is zero by Proposition~\ref{ann}.
In either case $V_q^*=S_q+U$.

Since $\SO(j)$ is connected and $F_j$ is simply connected,
both $B\SO(j)$ and $X_j$ are simply connected. Thus the choice
of basepoint paths in the following pinch maps is immaterial.
For the odd seed, $F_1\simeq X_1$ since $B\SO(1)$ is a point,
and $\pi_3(F_1)$ realizes every value.
The oriented normal lines on $S^3$ are trivial and the
differences in Section~\ref{conv} generate $\R$. We need only
a Haefliger structure here. The even seed is the torus of
Section~\ref{conv}. Inductively take the product with $L$ to
supply any prescribed element of $U$. For $q\ge4$ the other
factor is the regular foliation on $M_{q-2}$ obtained at the
preceding step, so Section~\ref{tests} applies directly.
For $q=3$, choose
the element of $\pi_3(F_1)$ as a pinch sum of classes of
Thurston foliations on $S^3$, using a degree $-1$ map for
negative signs. Naturality under the product of the pinch with
$\mathrm{id}_L$ gives the same product calculation, since the
fundamental class maps to the signed sum of the classes on the
copies of $L\times S^3$.

For $q\ge3$, add the remaining element of $S_q$ by pinching a ball
in the product $M$ to obtain $M\to M\vee S^d$. This map sends
$[M]$ to $[M]+[S^d]$ with the sphere oriented accordingly.
The sphere map lifts to $F_q$, so the normal map on the wedge
factors up to homotopy through collapse of the sphere. The pinch
followed by this collapse is homotopic to the identity relative
to the complement of the ball. Thus the oriented normal bundle
is unchanged. An epimorphism exists by the factor projections and
the parallelizability of the last factor. Restriction to one copy
of $L$ detects $p_1$ when $r>0$. At each step regularize as in
Section~\ref{conv} before using the foliation in the next product.
The prescribed epimorphism on the final product need not split.
This proves Theorem~\ref{fixed}.
\end{proof}

\begin{corollary}[A fixed pair with maximal Pontryagin power]\label{maxpower}
Let $q\ge2$ and $r=\lfloor q/2\rfloor$. In Theorem~\ref{fixed}
one can choose
\[
\begin{array}{c|c|c}
 q&M_q&\nu_q\\\hline
 2r&L^r\times S^1&\bigoplus_{j=1}^r Q_j\\
 2r+1&L^r\times S^3&\bigoplus_{j=1}^r Q_j\oplus\eps^1 .
\end{array}
\]
With this choice, $p_1(\nu_q)^r\ne0$ in $H^{4r}(M_q;\R)$.
The pair is independent of both the period vector and the
prescribed homotopy class of epimorphisms.
\end{corollary}

\begin{proof}
For $q=2r+1$ use Proposition~\ref{productsource} directly.
For $q=2r$ change its initial step. On $L\times S^1$ pull
back the horizontal foliation from $L$. Its degree-five periods
vanish since the classifying map factors through $L$. Add the
desired vector by pinching a ball and using the surjection
$\pi_5(F_2)\to V_2^*$ of Section~\ref{conv}. As above, the
sphere contributes a nullhomotopic normal map, so the oriented
normal is still the pullback of $Q$. The horizontal splitting
gives a projection onto $Q$. Regularize with any prescribed
epimorphism. Each further step takes the product with $L$ to
supply the $U$ component, adds the $S_q$ component by pinching,
and regularizes again. It adds precisely one summand $Q_j$
to the normal bundle.

Put $x_j=p_1(Q_j)$. Then $x_j^2=0$ by dimension and
$p(\nu_q)=\prod_j(1+x_j)$ by the Whitney formula over $\R$. Thus
\[
  p_1(\nu_q)^r=r!\,x_1\cdots x_r,\qquad
  \langle p_1(\nu_q)^r,[L^r\times\{*\}]\rangle
  =r!\,(3\operatorname{sign}L)^r\ne0.
\]
More generally, for positive $i_1,\ldots,i_k$ of sum $s\le r$,
we obtain in $H^{4s}(M_q;\R)$
\[
   p_{i_1}(\nu_q)\cdots p_{i_k}(\nu_q)
   =\frac{s!}{i_1!\cdots i_k!}\,p_s(\nu_q)\ne0.
\]
Each square-free monomial on $s$ indices occurs on the left once
for each ordered division of its indices into blocks of the
specified sizes. Restriction to $s$ factors $L$ detects $p_s$.
\end{proof}

The degree $4r$ is the largest multiple of four allowed by
Bott vanishing. Lawson \cite[p.~397, after Corollary 7]{Lawson}
observed that products detect the universal power in codimension
$2r$. See also \cite[p.~124]{Hu85}, \cite[Theorem 5.1 and the
following discussion]{Hu23} and \cite[Section 2 and (25) in Section 3]{Hu24}.
For $q=2r+1$ the last product in Morita's proof
\cite[Section 3, pp.~258--259]{Morita} already combines this power
with one varying secondary period. Here the same pair realizes
every period vector for each prescribed epimorphism class.
For $2\le q\le4$ this follows directly from
Corollary~\ref{small} by pinching and regularization.
In higher codimension Proposition~\ref{productsource} supplies
the argument without assuming full spherical surjectivity.

On this pair monomials of equal weight are proportional. For
instance $p_1^2=2p_2$ when $r\ge2$. This calculation does not settle Morita's
question on universal injectivity in degree $4k$ for codimension
$2k$ \cite[Remark 3(2), p.~259]{Morita}. For the broader question
see \cite[p.~32, discussion after Question 9.2]{NY}, and for a
partial result see \cite[Theorem 2.2]{Hu24}.

\subsection*{The question of a trivial normal bundle}

\begin{corollary}[A criterion for spherical realization]\label{criterion}
Let $q\ge2$ and $d=2q+1$. The following are equivalent.
\begin{enumerate}
\item[(i)] $S_q=V_q^*$. Every period vector is realized by a
framed Haefliger structure on $S^d$.
\item[(ii)] Every vector is realized by a smooth codimension-$q$
foliation with trivial oriented normal bundle on some closed
oriented $d$-manifold, which may depend on the vector.
\item[(iii)] There exists a closed oriented $d$-manifold $M$
on which every $v\in V_q^*$ is realized by a smooth transversely
oriented codimension-$q$ foliation with
\[
 p_i(\nu_v)=0\quad\text{in }H^{4i}(M;\R)
 \quad\text{for }0<4i<q.
\]
The oriented normal bundle $\nu_v$ may depend on $v$.
\end{enumerate}
When these conditions hold one can take $T^d$ with trivial
normal bundle and any prescribed homotopy class of epimorphisms
$TT^d\to\eps^q$. For $q\ge3$ the conditions are also equivalent
to $U\subseteq S_q$.
\end{corollary}

\begin{proof}
Given (i), pull back by a degree-one map $T^d\to S^d$ and
regularize as in Section~\ref{conv}. The torus is parallelizable
and the pullback preserves the periods. This proves both
(ii) and (iii). Compare the proof of \cite[Theorem 4.5]{Hu85}.

Given (ii), realize $v/m_q$. A trivialization lifts the
classifying map to $F_q$. By Lemma~\ref{multiple}, $m_q$ times
the image of the fundamental class in $H_d(F_q;\Z)$ is spherical,
so $v\in S_q$.

Given (iii), fix $M$ and take $m$ to be the exponent of the
torsion subgroup of $\bigoplus_{0<4i<q} H^{4i}(M;\Z)$, with
exponent one for the trivial group. Finite generation gives
a single $m$ killing all the indicated integral $p_i(\nu_v)$.
Choose $b=b(q,m)$ from Lemma~\ref{uniform} before choosing $v$.
Now realize $w=v/b$ by a foliation with classifying map
$f_w:M\to X_q$. The lemma lifts $b(f_w)_*[M]$ to $\pi_d(F_q)$,
giving $v\in S_q$. The last equivalence follows from
Proposition~\ref{productsource}.
\end{proof}

The proof uses only additivity of $S_q$. In (iii) even varying
sources would suffice given a common integral annihilator $m$.
A multiplier depending on the vector would only put a multiple
of each vector in $S_q$. The structures in (i) may be singular.
A regular foliation with trivial normal on the sphere itself
would require $q$ independent tangent vector fields there.
For $q=5$ this is impossible, since $S^{11}$ admits at most
$\rho(12)-1=3$ such fields \cite[Theorem 1.1]{Adams}.

Corollary~\ref{small} gives (i) for $2\le q\le4$. We next treat
$q=5$. The bundles in Corollary~\ref{maxpower} have $p_1\ne0$
and so do not satisfy (iii) for $q\ge5$.

\subsection*{Two lines in codimension five}

Use the coordinates of Section~\ref{ker}. Put
\[
 P_0=z_3^2,\qquad P_4=z_1^2 z_4,\qquad P_5=z_1z_5,\qquad
 \theta(v)=(v(P_0),v(P_4),v(P_5)).
\]
In particular $R_6=P_0-2P_5$. Let $\kappa_1,\kappa_2,\kappa_3$
be dual to $z_1^4,z_1^2z_2,z_1z_3$ in $V_3$ and put
$\ell_j=\R\,\bar D^*\kappa_j$.

\begin{corollary}[Two-line criterion]\label{twolines}
In codimension five,
\[
 W=\ker\theta\subseteq S_5,\qquad
 U\cap W=\ell_1,\qquad U+W=W\oplus\ell_2\oplus\ell_3 .
\]
Consequently $S_5=V_5^*$ if and only if
$\ell_2+\ell_3\subseteq S_5$.
\end{corollary}
\begin{proof}
A basis of $V_5$ consists of $P_0,P_4,P_5$ and
\[
 z_1^6,\quad z_1^4z_2,\quad z_1^2z_2^2,\quad
 z_1^3z_3,\quad z_1z_2z_3 .
\]
Indeed each polynomial contains a factor $z_1=e_1/2$ or a
factor $z_3$, which belongs to the ideal $(e_1,e_3)$. None
involves $e_6$. Triangularity and Lemma~\ref{kos} give both
basis assertions. In the stabilized rank-six evaluation of
Lemma~\ref{pair}, $Z(t)=\prod_{i=1}^3(1+a_i t)$, so
$z_4=z_5=0$ and $e_6=z_3^2$ on this family. The first
three nonconstant coefficients of $Z$
are algebraically independent on the positive parameter domain
by the Vandermonde determinant. After division by $z_3^2$
the five displayed monomials give linearly independent functions
modulo constants, while $P_0,P_4,P_5$ give $1,0,0$.
This proves $W=\ker\theta$ and $\dim W=5$.

Differentiate before restricting the rank. Since $2Dz_j=z_{j-2}$
for $j\ge2$ and $Dz_1=0$,
\[
 2\bar D(P_0,P_4,P_5)=(2z_1z_3,z_1^2z_2,z_1z_3),\qquad
 2\bar D(z_1^4z_2)=z_1^4.
\]
Thus $\bar D$ is onto. As $c\ne0$, the three lines span $U$.
Their indicated generators have $\theta$-images $0$,
$(0,1/2,0)$ and $(1,0,1/2)$, proving the decompositions.
The proof of Proposition~\ref{productsource} gives
$W\subseteq S_5$ and $V_5^*=S_5+U$. If $S_5$ contains both
lines, additivity gives $U\subseteq W+\ell_2+\ell_3\subseteq S_5$,
so $S_5=V_5^*$. The converse is immediate. The criterion requires
entire lines, since we do not assume that $S_5$ is a real vector space.
\end{proof}

\subsection*{Keeping the metric connection fixed}

The paired-root differences leave the three-dimensional
quotient $V_5^*/W$. The double used for $N=6$ in
Section~\ref{caps} varies on $R_6$, so its image modulo $U+W$
supplies the one-dimensional quotient $V_5^*/(U+W)$ by
additivity. To obtain all three coordinates of $\theta$ from
doubles we compute more than the value on $K_N$. In particular,
one intermediate calculation involves polynomials of weight four
with only even indices. We retain the actual connection paths.

Use the geometric construction of Section~\ref{glue} with
$A\ge2$, $B=b+1$, $b=1,2,3$, now allowing $4\mid A$ or $4\mid N$.
Choose an oriented isomorphism
$\mathcal Q\simeq\pr_M^*Q_0$ over $M\times I$, for instance by
transport in the interval. Fix a metric connection $\nabla^0$ on
$Q_0$. On this bundle choose paths depending smoothly on $\lambda$
from $\nabla^0$ to Bott extensions under the isomorphism.
For any polynomial $H$ of weight $A$ put
\[
 L_\lambda(H)=\int_{[0,1]\times M} H(\widetilde F_\lambda),\qquad
 \mathcal I_B(H')=\int_X H'(F_\xi^\B)
\]
where $H'$ has weight $B$. For a polynomial $P$ of weight $N$
let $P_{A,B}$ be the bidegree $(A,B)$ part obtained by multiplying
the two determinant series, with ranks $A-1$ and $B$.

\begin{lemma}[Gluing with a fixed initial connection]\label{fullpath}
The family normal of the double admits a smooth identification
with the pullback of a single bundle on $M\times\widehat X$.
On that bundle there are paths depending smoothly on $\lambda$
from one fixed metric connection to Bott extensions, with
\[
 L^{\rm dbl}_\lambda(P)=
   ((L_\lambda-L_{\lambda_0})\otimes \mathcal I_B)(P_{A,B})
\]
for every weight-$N$ polynomial in rank $N-1$. In particular
$L^{\rm dbl}_{\lambda_0}=0$ on this entire polynomial space.
The resulting family with these paths satisfies the input
hypotheses for a further double.
\end{lemma}
\begin{proof}
Pull back the input isomorphism by
$(m,u,\lambda)\mapsto(m,\ell_\lambda(u))$ in the splitting
of Lemma~\ref{stableflat}. Over the external interval the result
identifies the normal with the pullback of
\[
  \pr_M^*Q_0\oplus\pr_{\widehat X}^*T_{\verti}\widehat X .
\]
The identification may vary with $\lambda$. On this fixed bundle
take the sum of the pullback of $\nabla^0$ and the metric connection
on the vertical summand from Section~\ref{glue}. The latter splits
on the collars, with trivial radial line throughout the band.
Regroup that line with the first summand on $W_0=M\times[0,1]$.
The initial $W_0$ block is $\pr_M^*(\nabla^0\oplus\dd)$. In particular
the curvature of this block has no component in the band
direction, even after transport back by the isomorphism.

Use the two stages of Proposition~\ref{double}. For the second,
extend the prescribed paths from the ends of $W_0$ smoothly in
$\lambda$. At the final time extend the leafwise bracket connection
using the orthogonal complement of the leaf planes for a fixed
metric on $W_0$. This complement varies smoothly with the
parameter. Use a reference connection in these directions and
blend this extension
with the prescribed endpoints by cutoffs supported where the
foliation is a product on the end collars. Both extensions agree
leafwise there. Interpolate affinely from the fixed initial block
to the resulting endpoint and blend with the prescribed paths on
the same collars. This preserves both endpoints. A common smooth
reparametrization makes paths constant near the time endpoints
without changing their integrals.

In the first stage the stationary $M$ block on a cap cannot
supply degree $2A-1$. On the band the stationary $W_0$ block
would have to supply degree $2A$, impossible for a pullback
from $M$ even when $A=4$. In the second stage the $W_0$ block
may mix the normal and radial directions. The stationary block
pulled back from $Y$ supplies only even degrees on the odd-dimensional
$Y$, so the band still contributes zero. On each cap only bidegree
$(A,B)$ contributes. With the path differential first, the opposite
cap orientations give the stated difference. The same paths work
for all $P$. We identify the integral with a secondary period only
for $P$ in the relative space.
\end{proof}

\subsection*{Proof of Theorem~\ref{five}}

For a polynomial $H$ of weight $B$, write $H[E]$ for evaluation
on the coefficients of the determinant series $E(t)$. The cap
functionals are
\[
\begin{aligned}
 \mathcal I_2(H)/J_1&=H[1+t+t^2],\\
 \mathcal I_3(H)/J_2&=H[1-2t+2t^2],\\
 \mathcal I_4(H)/J_3&=H[1-3t+4t^2-2t^3]+H[1+t^4].
\end{aligned}
\]
Indeed, compare with the full Levi--Civita connection pulled
back from the base as in Lemma~\ref{I}. On the split-to-Bott
segment the elementary coefficients at the two endpoints,
with $\mu=1$, are
\[
\begin{array}{c|c|c}
 B&\text{split}&\text{Bott}\\ \hline
 2&(0,0)&(-1,0)\\
 3&(0,1,0)&(-2,2,0)\\
 4&(0,1,0,0)&(-3,4,-2,0).
\end{array}
\]
On the full-to-split metric segment for $B=2$, the off-diagonal
curvature is $\dd s\wedge a-sv\wedge h$. Its square is
$-2s\,\dd s\wedge h\wedge\mu$, giving $J_1$ for $e_2$ as $s$
runs from one to zero. The other monomial $e_1^2$ contributes
$J_1$ on the second segment. In weight two
$H[1-t+t^2]=H[1+t+t^2]$ since $e_1$ enters only squared.
For $B=3$ every metric term of
weight three vanishes. For $B=4$ the identity for $e_2^2$ and
$e_4$ in the proof of Lemma~\ref{I} gives the same metric integral
$J_3\int_1^0 -4s(1-s^2)\,\dd s=J_3$ for each. The first cancels
the subtraction at the split endpoint and the second gives
the term $H[1+t^4]$.

Write $D_b$ for the operation of Lemma~\ref{fullpath} using
$B=b+1$. Start with the Thurston family of Section~\ref{conv},
denoted by $\mathcal T$, and the weight-three paired family
$\mathcal E$ of Lemma~\ref{pair} with $a_1=1$ and $\rho$
varying in a compact interval of positive length in $(0,\infty)$.
On the input blocks the differences of the path integrals are
multiples of evaluation at $1+t$ and $(1+t)^2$, respectively.
Indeed in rank one the only monomial of weight two is $e_1^2$,
and in rank two every monomial of weight three belongs to $V_2$.
The respective scalar factors are
\[
 d_{\mathcal T}=g(\lambda)-g(\lambda_0),\qquad
 d_{\mathcal E}=2C_B(\rho^{-1}-\rho_0^{-1}),
\]
with $C_B$ from Lemma~\ref{pair}. Both vary over nondegenerate
intervals. For $\mathcal E$ the differences on $(e_1^3,e_1e_2)$ are
exactly $(8,2)d_{\mathcal E}$. We use this particular direction.

Applying Lemma~\ref{fullpath} gives the following three
$\theta$-vectors, each multiplied by the factor in its row.
Use the same hyperbolic surface for both occurrences of $D_1$.
\[
\begin{array}{c|c|ccc}
 &\text{factor}&P_0&P_4&P_5\\ \hline
 D_3(\mathcal T)&d_{\mathcal T}J_3&
      158/512&-171/512&105/512\\
 D_2(\mathcal E)&d_{\mathcal E}J_2&
      0&1/2&0\\
 D_1(D_1(\mathcal T))&d_{\mathcal T}J_1^2&
      10/256&23/256&3/256
\end{array}
\]
Here is a coefficient calculation of the table. For each column
polynomial $P$, the entries from top to bottom are
\[
\begin{aligned}
 &[x^2y^4]\big\{
 P[(1+xt)(1-3yt+4y^2t^2-2y^3t^3)]
       +P[(1+xt)(1+y^4t^4)]\big\},\\
 &[x^3y^3]\,P[(1+xt)^2(1-2yt+2y^2t^2)],\\
 &[x^2y^2z^2]\,P[(1+xt)(1+yt+y^2t^2)(1+zt+z^2t^2)] .
\end{aligned}
\]
For the first row write $u_j$ for the coefficients of the
square root of the cap series, before introducing the weight
variable $y$. Extracting $x^2$ gives
\[
 \left(\frac{u_2^2-u_1u_3}{4},\
       \frac{u_4}{4}+\frac{u_1u_3}{2}-\frac{u_1^2u_2}{8},\
       \frac{u_4}{4}-\frac{u_1u_3}{8}\right).
\]
Sum this expression at $(-3/2,7/8,5/16,11/128)$ and
$(0,0,0,1/2)$. In the second row the input square root is $1+xt$,
so only $P_4$ contributes, with the cubic coefficient of
$\sqrt{1-2t+2t^2}$. In the third row the quadratic coefficients
of the three square roots are $-1/8,3/8,3/8$, and their linear
coefficients are all $1/2$. Terms of higher degree in any one
variable can be discarded. In the first row $P_0-2P_5$ gives
$-13/128$, in agreement with Section~\ref{caps}.

To check the iteration in the third row, consider the first
double $D_1(\mathcal T)$ on $S^3\times\widehat X$ for $b=1$.
This is a codimension-three family on a closed seven-manifold.
By Lemma~\ref{fullpath} its weight-four functional is
\[
 L'_\lambda(H)=d_{\mathcal T}J_1[x^2y^2]\,
       H[(1+xt)(1+yt+y^2t^2)] .
\]
Here $e_1=x+y$, $e_2=xy+y^2$ and $e_3=xy^2$. Hence on
$(e_1^4,e_1^2e_2,e_1e_3,e_2^2)$ the values are
$d_{\mathcal T}J_1(6,3,1,1)$. The last entry is a chosen path
integral. It must be retained even though $e_2^2$ does not give
a relative period. Use the same paths and their common initial
connection for the next input. Since $L'_{\lambda_0}=0$ on all
four monomials, the second application in bidegree $(4,2)$ takes
exactly the coefficient of $x^2y^2z^2$ above. To isolate the last
entry, set the first block series equal to $1+ut^2$ and extract
$[u^2z^2]$ after multiplying by $1+zt+z^2t^2$. The terms
$ut^2/2-u^2t^4/8$ in $\sqrt{1+ut^2}$ give its contribution
$(1/16,-1/32,-1/32)$ to the third row.

The displayed matrix has determinant $-9/4096$. All three
families have stably flat normals by the splitting of
Lemma~\ref{stableflat}, starting with a trivial line or the
stably flat paired normal. In codimension five only $p_1$ enters
Lemma~\ref{uniform}. It is torsion by stable flatness. Take $m$
to be a common multiple of the torsion exponents in integral
degree four of the three fixed compact sources. Thus a single
$b=b(5,m)>0$ puts all their multiplied period vectors in $S_5$.
In each row, differences of the multiplied scalar factors contain
an interval about zero. By additivity $\theta(S_5)$ contains the
three entire row lines and hence equals $\R^3$.

For clarity, the inclusion $W\subseteq S_5$ in
Corollary~\ref{twolines} needs only the paired family. Apply
Lemma~\ref{uniform} to its fixed source. Sums of the multiplied
differences contain a neighborhood of zero in $W$ by
Section~\ref{conv}, hence generate $W$. This argument for
Theorem~\ref{five} uses neither the product with $L$ nor the
two-parameter variation in codimension two.
For any $v\in V_5^*$ choose $s\in S_5$ with $\theta(s)=\theta(v)$.
Then $v-s\in\ker\theta=W\subseteq S_5$. This proves $S_5=V_5^*$.
Corollary~\ref{criterion} gives the torus realization. \hfill$\square$

\subsection*{Fiber integration and the two kernels in Nariman's question}
Let $M$ be a closed connected oriented smooth $q$-manifold and
$G=\mathrm{Diff}_+^\infty(M)$ with its smooth topology. Write
$G^\delta$ for the same group with the discrete topology. On the
universal flat bundle $\pi:E^\delta\to BG^\delta$ let
$\nu:E^\delta\to X_q$ classify the horizontal foliation.
Recall $d=2q+1$. For $P\in V_q$ set
\[
 A_M(P)=\pi_!\nu^*\Delta(P)\in H^{q+1}(BG^\delta;\R).
\]
For $n=\dim M$ and $m>2n$, the kernel comparison in
\cite[Question 7.4]{NarVE} concerns the maps
\[
\begin{aligned}
 H^m_{\mathrm{GF}}(\mathfrak a_n,\mathrm O(n);\R)
    &\longrightarrow H^{m-n}_{\mathrm{cts}}(G;\R),\\
 H^m(Y_n//\mathrm O(n);\R)&\longrightarrow H^m(Y_M//G;\R).
\end{aligned}
\]
The first is continuous fiber integration for the Lie algebra
$\mathfrak a_n$ of formal vector fields, as in
\cite[Theorem 3.3 and Corollary 3.5]{Losik}. The second is
pullback along the map induced by the vertical frame bundle.
Here $//$ denotes the homotopy quotient and $Y_M$ is the total
space described below. For $(n,m)=(q,d)$ identify the first
domain with $V_q$ by \cite[Theorem 2.10]{AC}, denote the first
map by $I_M$ and let $\beta$ forget continuity. Thus we have
\[
 V_q\xrightarrow{I_M} H^{q+1}_{\mathrm{cts}}(G;\R)
      \xrightarrow{\beta} H^{q+1}(BG^\delta;\R).
\]

\begin{corollary}[Joint periods after fiber integration]\label{integrated}
For $2\le q\le5$ evaluation gives a surjection
\[
 H_{q+1}(BG^\delta;\Z)\longrightarrow V_q^*,
 \qquad z\longmapsto\big(P\mapsto\langle A_M(P),z\rangle\big).
\]
It remains onto on the image of the discrete group homology of
diffeomorphisms compactly supported in any fixed coordinate ball,
even in the identity path component of the ball group.
With the conventions below $\beta I_M=A_M$ and the two kernels compared in
\cite[Question 7.4]{NarVE} both vanish for $(n,m)=(q,2q+1)$.
In particular, for $q=5$ the comparison $\beta$ is injective on
the eight-dimensional subspace $I_M(V_5)$ in degree six.
\end{corollary}

\begin{proof}
\emph{The disk calculation.}
By Corollary~\ref{small} and Theorem~\ref{five}, any
$v\in V_q^*$ is represented by a single based map $f:S^d\to F_q$.
We apply the disk construction of \cite[Theorem 4.2, (11) and
Remark 4.3]{Hu23} to this map. Choose a closed disk $U$ in the given
oriented chart. Let $D=\mathrm{Diff}^\infty(U,\partial)$ consist
of diffeomorphisms equal to the identity near the boundary and
put $L=\operatorname{hofib}(BD^\delta\to BD)$. Denote by
$\mathcal S_U$ the space of lifts of the tangent classifier of $U$
through the normal map, replaced by a fibration. The lifts agree
with the point-foliation lift on a germ of a boundary collar.
The relative Mather--Thurston map $\tau:L\to\mathcal S_U$
induces an integral homology isomorphism
\cite[Theorem 5.1]{NarFlat}.

Write $j:L\to BD^\delta\to BG^\delta$ for extension by the
identity and $\mathrm{ev}:\mathcal S_U\times M\to X_q$ for
evaluation after extension by the point lift off $U$.
The nullhomotopy built into $L$ trivializes the underlying
$D$-bundle up to homotopy, hence also the associated $M$-bundle.
In this trivialization the horizontal classifier is homotopic to
$\mathrm{ev}\circ(\tau\times\mathrm{id}_M)$ by \cite[(5.2)]{NarFlat}
on $U$ and the unchanged lift outside. Thus
\[
 j^*A_M(P)=\tau^*\big(\mathrm{ev}^*\Delta(P)/[M]\big),
\]
where the slash denotes slant product, with the base first.

Choose the tangent classifier constant on $U$ using a framing.
Inside $U$ deform the reference lift to be constant on a smaller
disk $K$, leaving a boundary collar of $U$ fixed. This is possible
by contracting $K$ inside $U$ and extending the homotopy relative
to the collar. Use the resulting constant value as basepoint of
the fiber $F_q$. Insert $f$ on
\[
 (S^{q+1}\times K)/
 \big(\{*\}\times K\ \cup\ S^{q+1}\times\partial K\big)
       \cong S^{q+1}\wedge S^q
\]
using an orientation-preserving identification with $S^d$ and
keeping the deformed reference lift off $K$. This defines
$a:S^{q+1}\to\mathcal S_U$. Choose $x\in H_{q+1}(L;\Z)$ with
$\tau_*x=a_*[S^{q+1}]$ and put $z=j_*x$. Only a homology class
is lifted. The reference family factors through $M$, so its
degree-$d$ pairing vanishes. Subtracting it localizes the pairing
to the relative fundamental class of $S^{q+1}\times K$.
Writing $\iota:F_q\to X_q$ for the fiber map, we obtain
\[
 \langle A_M(P),z\rangle
   =\langle f^*\iota^*\Delta(P),[S^d]\rangle=v(P)
       \qquad(P\in V_q).
\]
In fact $L\to BD^\delta$ lifts up to homotopy to $BD_0^\delta$
for the identity path component $D_0$ of $D$. Its composite to
$B\pi_0D$ is null since it factors through the nullhomotopic
map to $BD$, and $BD_0^\delta$ is the homotopy fiber of
$BD^\delta\to B\pi_0D$. Thus the cycle can be taken in
$D_0^\delta$, without assuming that $D$ is connected or
that $j_*$ is injective.

\emph{The continuous map.}
We give the comparison with Losik's construction.
A relative cocycle representing $P$ gives a closed invariant
$d$-form $\eta$ on formal frames modulo $\mathrm O(q)$ by
evaluation on the Gelfand--Kazhdan form. We use the
normalization of Section~\ref{conv}. A continuous cochain on
formal vector fields depends on finitely many Taylor coefficients,
and this evaluation requires only finitely many further
coefficients. We can thus work on the bundle $J\to M$ of
frames modulo $\mathrm O(q)$ of sufficiently high finite order.
We use this same form for the continuous cocycle and the
characteristic class, with no change of curvature normalization.

In $C^a_{\mathrm{cts}}(G;\Omega^b(J))$ take $gh=g\circ h$,
$g\cdot\omega=(g^{-1})^*\omega$ and the total differential
$\mathcal D=\partial+(-1)^a\dd_J$. Inversion transports the
opposite multiplication of \cite[Section 2.3]{Losik} to ours.
We use the standard inhomogeneous group differential $\partial$,
with sign $(-1)^i$ on the face multiplying $g_i$ and $g_{i+1}$
for $1\le i\le a$ (correcting the sign in the middle sum of
\cite[Section 2.1, p.~2]{Losik}). The action on forms is
continuous in the compact-open smooth topology by finite jet
order and the chain rule.

An auxiliary metric gives a smooth fiberwise contraction of
$J$ to a section. In exponential coordinates, first scale the
higher Taylor coefficients to zero and then contract the positive
definite forms parametrizing linear frames modulo $\mathrm O(q)$.
The homotopy operator is continuous, by integration over a
compact interval, and supplies primitives for closed forms in
degrees above $q$. Starting with $\eta$, remove in turn the
components of bidegree $(a,d-a)$, $0\le a\le q$, by subtracting
total coboundaries. The leading component is $\dd_J$-closed at
each step by the total cocycle equation. This yields
\[
  \eta+\mathcal D b=c,\qquad
  c\in C^{q+1}_{\mathrm{cts}}(G;\Omega^q(J)),\qquad
  \partial c=\dd_J c=0 .
\]
Indeed, writing $b=\sum_{a=0}^q b_a$ with $b_a$ of bidegree
$(a,d-a-1)$, the successive equations are
\[
 \dd_J b_0=-\eta,\qquad
 \partial b_{a-1}+(-1)^a\dd_J b_a=0\quad(1\le a\le q),
 \qquad c=\partial b_q.
\]
These are precisely \cite[(3.1)]{Losik} with $p=q$ and
$b_a=\nu_{a,d-a-1}$, pulled back to formal frames modulo
$\mathrm O(q)$. The projection identifies $H^q(J;\R)$
$G$-equivariantly with $H^q(M;\R)$. Evaluation on $[M]$ is
$G$-invariant since $G$ preserves orientation. Thus taking
the class of each value of $c$ and evaluating gives the
scalar cocycle defining $I_M(P)$.

For two cohomologous relative cocycles work at a common order
large enough also for the invariant primitive of their difference.
The resulting $c$'s differ by a total coboundary. The columns
$a<q$ of its primitive can again be removed in order since their
form degrees are above $q$. Its column $q$ is then closed in
the form direction. Thus the difference on $H^q(J;\R)$ is a
group coboundary. No equivariant contraction is required.

To identify the discrete image, test on a flat $M$-bundle over
a closed oriented smooth $(q+1)$-manifold $B$. Use a good cover
with locally constant transitions $x_i=g_{ij}x_j$ in fiber
coordinates. On the associated $J$-bundle the forms $\eta$
in the flat charts glue to a representative of the characteristic
class of the horizontal foliation pulled back from the total
space of the $M$-bundle
\cite[Theorem 2.10 and the construction following (6.8)]{AC}.
In the full \v Cech--de Rham complex use ordered overlaps
and the same total sign. On an overlap indexed by $i_0,\ldots,i_a$
evaluate a cochain $u$ in chart $i_0$ as
\[
       u(g_{i_0i_1},\ldots,g_{i_{a-1}i_a}).
\]
The first face pulls back by $g_{i_0i_1}^{-1}$, and the middle
faces use $g_{ij}g_{jk}=g_{ik}$. Hence this substitution takes
$\partial$ to the \v Cech differential. The coefficient forms
are constant in the base directions in these charts.

Choose a smooth section of the jet bundle over the flat total
space using a vertical metric. Pull the identity
$\eta+\mathcal D b=c$ back along it and integrate over the
closed $M$-fibers on each overlap. With the base before the
fiber, integration commutes with the de Rham differential and
with restrictions. On the left this gives the Gysin class
modulo a total coboundary. On the right each fiberwise section
induces the inverse in cohomology to the jet projection, so the
result is the \v Cech cocycle evaluating $[c]$ on $[M]$. This
is the pullback of $\beta I_M(P)$. Such tests detect real
cohomology by rational realization of homology classes by
oriented manifolds. Thus $\beta I_M=A_M$. Rational realization
was used only for this comparison. The integral pairing above
gives $\ker I_M=0$ and injectivity of $\beta$ on $I_M(V_q)$.

\emph{The topological map.}
Use the notation of \cite[Sections 1 and 5]{NarVE}.
Write $H=\mathrm{GL}_q(\R)$.
Let $Y_q$ be the restriction of the universal complex frame
bundle to the $2q$-skeleton of $B\mathrm{GL}_q(\C)$ in the
Grassmannian model. This skeleton is also the $(2q+1)$-skeleton
since the Schubert cells are even-dimensional. Thus the homotopy
fiber $Y_q$ of the skeletal inclusion is $2q$-connected.
Let $Y_M=\mathrm{Fr}_{\mathrm{GL}}(M)\times_H Y_q$ be the total
space of the associated bundle. The second map in the question is
\[
  H^d(Y_q//\mathrm O(q);\R)\longrightarrow H^d(Y_M//G;\R).
\]
Indeed, for the vertical frame classifier $M//G\to BH$ we have
\[
   Y_M//G\simeq (M//G)\times^h_{BH}(Y_q//H),
   \qquad Y_q//H\simeq Y_q//\mathrm O(q).
\]
Restriction further to a fiber over $M//G$ therefore gives
the usual fiber restriction for
$Y_q\to Y_q//\mathrm O(q)\to B\mathrm O(q)$.

In the real Serre spectral sequence the bottom row has constant
coefficients. In total degree $d=2q+1$ only column zero can
contribute, by connectivity and $H^d(B\mathrm O(q);\R)=0$.
No differential enters this column. Outgoing differentials
can only reduce the subspace
\[
 E_\infty^{0,d}\subseteq E_2^{0,d}
  =H^d(Y_q;\R)^{\pi_0\mathrm O(q)}
  \subseteq H^d(Y_q;\R).
\]
Hence restriction is injective. This proves that the second
kernel is zero.
\end{proof}

For every $q\ge2$ the disk calculation applies to each
$v\in S_q$, and the continuous comparison has no upper dimension
bound. Thus $\ker I_M\subseteq\ker A_M\subseteq S_q^\perp$,
where $S_q^\perp$ is the annihilator in $V_q$.

The topological argument works for every $q\ge1$. In fact, the
same restriction is injective throughout $2q<m\le 2q+4$. In positive
fiber degrees the only other possible columns are $1,2,3$.
They vanish since the action extends to the connected group
$\mathrm{GL}_q(\C)$ and $H^i(B\mathrm O(q);\R)=0$ for $1\le i\le3$.
The bottom term $E_\infty^{m,0}$ is the image of
$H^m(B\mathrm O(q);\R)$, which vanishes on the total space.
Indeed, real Pontryagin monomials come by complexification from
$B\mathrm{GL}_q(\C)$, and the composite from $Y_q//\mathrm O(q)$
through $B\mathrm O(q)$ to this space factors up to homotopy
through the $2q$-skeleton $K$. To see this, in the model
$(E\mathrm O(q)\times Y_q)/\mathrm O(q)$ the right action is
$(e,y)a=(ea,ya)$. Extending this principal bundle to
$\mathrm{GL}_q(\C)$ gives the pullback of $Y_q\to K$ along
$[e,y]\mapsto [y]$, via $[(e,y),b]\mapsto([e,y],yb)$.

Corollary~\ref{integrated} answers the kernel comparison
in \cite[Question 7.4]{NarVE} for the stated pairs $(q,2q+1)$.
Zero kernels agree independently of the identification of their
domains. Our calculation of $\ker I_M$ uses discrete periods.
We do not establish compatibility of the section-space isomorphism
of \cite[Theorem 1.2]{NarVE} with fiber integration, or injectivity
of $\beta$ on all continuous cohomology \cite[Question 7.2]{NarVE}.

Losik \cite[Corollary 4.11]{Losik} asserted injectivity of continuous
fiber integration for all $m>2q$. We use only the construction
in his Section~3. The formal inclusion in his Remark~4.7 holds
in degree $2q+1$ but fails in general (Section~\ref{history}).
For surfaces see Bowden \cite{Bowden}, the disk proof in
\cite[Theorem 3.27]{NarSurface} and \cite[Theorem 10.7]{Hu23}.
In genus at least six the two continuous lifts form a basis in
degree three \cite[Section 7.A, p.~30]{NarVE}.
For $q=3$, Hurder \cite[Theorems 11.1 and 11.6]{Hu23} states
the three-coordinate surjection on rational homology.
For $q=4$ the same disk transfer applies to \cite[Theorem B]{Kuosa}.
For other fiber integrals see \cite[Theorem 6.9 and Remark 6.10
in the preprint]{NarFlat} and \cite[Proposition 8.3 and Section 12]{Hu23}.
In dimension five Theorem~\ref{five} supplies all eight coordinates
simultaneously.

\section{The relative-to-absolute map and earlier results}\label{history}

\subsection*{Spherical and fixed-manifold results}
In codimensions one and two, joint surjectivity follows from
\cite{Thurston,Ras} and \cite[Theorem 2.5]{Hu85}. In codimension
three it is stated in \cite[Theorem 11.1]{Hu23} in spherical form.
Our proof in this case combines the paired-root and product
tests of \cite{Heitsch,Morita}. For the spherical comparison
see also \cite[Proposition 1.6 and Remark 1.8]{Hu85}.
To see the distinction in rank, for $q=3$ write
$t=(a_1+a_2)^2/(a_1a_2)$. The three normalized evaluations
on $e_1^4,e_1^2e_2,e_1e_3$ are $16t^2,4t(t+2),4t$,
respectively, up to the common factor. Their differences span
two dimensions. The relation
$P=e_1^4-4e_1^2e_2+8e_1e_3=0$ on this family is the weight-four
identity in Metoki's calculation of codimension-four residues
\cite[Remark 3.4, (3.5)]{Metoki}. In the product test
$\bar D P=4e_1^2\ne0$, which supplies the missing direction. At the level of rational functions, including
the extra framed polynomial $e_2^2$ gives $(t+2)^2$, adding a
constant to the span without increasing the rank of the
differences. For the role of the constant function in additive
generation see \cite[Proposition 2.8 and the following example]{Hu81CMH}.
This calculation requires no framing of the family. Compare
\cite[Remarks 2.4 and 2.9]{Hu85}.
Hurder \cite[Theorem 2.7(b) and Remark 2.8]{Hu85} also stated the
codimension-four spherical conclusion. The rank of the particular
residue family cited there and a separate proof with the missing
directions are discussed in \cite{Kuosa}. A rank bound on one
construction is compatible with the claimed conclusion.
Theorem~4.5 of \cite{Hu85} gives distinct concordance classes on a
manifold with a trivial subbundle, using specified dual homotopy
invariants. It does not by itself identify the image of the whole
relative period map used here. The notation $V_q$ in that paper
differs from ours.

Hurder and Lehmann \cite[Fact 2 and Theorems 10--11]{HL} start
from spherically detected coordinates. For $q=3$, the numerical
bound in Fact~2(a), read literally with Fact~2(b), already
gives all three relative coordinates. Fact~2 refers to [H1] and [H2]
in that paper. Compare the list on p.~649 with the framed list
on pp.~653--654, which refers to \cite[p.~121]{Hu85} and
contains $h_2c_2$ but omits $h_1c_3$.
Our argument uses neither list. Theorem~10 modifies a
given foliation using a splitting, and Theorem~11 uses a trivial
subbundle. Their selected classes have the form $h_1c_J$
\cite[p.~647]{HL}. In Lemma~\ref{kos} these have a factor $e_1$.
For every $q\ge4$, the weight-$(q+1)$ monomial $e_3e_{q-2}$ belongs
to $V_q$ and lies outside that span. Thus prescribing the selected
coordinates alone leaves other directions undetermined.

\subsection*{The relative-to-absolute map}
Let $W_q$ denote the framed Weil algebra, distinct from the period
subspace $W$. It is obtained from the algebra $WO_q$ of
Section~\ref{conv} by adjoining $y_i$ with $\dd y_i=e_i$ also for
even $i\le q$. Write
\[
  j_q:H^*(WO_q;\R)\longrightarrow H^*(W_q;\R)
\]
for the map induced by inclusion and $j_q^m$ for its degree-$m$
part. This is a map between formal models. It is separate from
the characteristic map to the cohomology of a Haefliger space
and from integration along the fibers of a manifold bundle.

Hurder \cite[p.~116]{Hu85} records the injection in degree
$2q+1$, an isomorphism for even $q$. The formal inclusion used
on the second page of the spectral sequence in
\cite[Remark 4.7]{Losik} fails in general for $m>2q$.
Nariman \cite[Remark 7.3, p.~31]{NarVE} gives the counterexample
$[h_3c_2^2]$ in degree thirteen for $q=4$, written $[y_3e_2^2]$
here. Failure of this step alone does not determine the kernel
of continuous fiber integration. In the same remark Nariman
separately outlines why this class also maps to zero under
continuous fiber integration for a closed oriented real-hyperbolic
four-manifold. We compute the formal kernel in all degrees using
the classical Vey basis.

\begin{theorem}[Kernel of the relative-to-absolute map]\label{kernel}
For every $q\ge1$,
\[
   \ker j_q=\sum_{1\le 2a\le q}[e_{2a}]\,H^*(WO_q;\R).
\]
\end{theorem}
\begin{proof}
Every displayed generator becomes exact in $W_q$. We prove the
reverse inclusion by separating the remaining relative basis
elements with coefficients of an untruncated differential.

Apply Vey's theorem \cite[Theorem 2, pp.~79--80]{Godbillon} with
the odd indices as the allowed exterior indices. The polynomial
part of the relative cohomology has basis the monomials in the
even-indexed $e_j$ of weight at most $q$, including $1$.
For the remaining classes see also \cite[Proposition 5.6]{Hu23}.
They are represented by $v=y_I e_J$, where $I$ is a nonempty
increasing list of distinct odd indices, $J$ is a multiset and
all indices lie in $\{1,\ldots,q\}$. With $i=\min I$ and
$w=\sum_{s\in J}s$, the conditions are
\[
 w\le q,\qquad i+w>q,\qquad i\le s\quad
                  \text{for every odd }s\in J .
\]
In particular $J$ is nonempty. Put $\delta=i+w-q$, so that
$1\le\delta\le i$. If some $s\in J$ satisfies $s<\delta$, then
$s$ is even. Removing one occurrence of $e_s$ leaves a relative
cocycle since $i+w-s>q$. Thus $[v]$ lies in the displayed ideal.

Suppose now that all $s\in J$ satisfy $s\ge\delta$. Let $\widetilde{\dd}$ be
the differential on the absolute algebra before truncation, and
let $\sigma$ be the linear lift of truncated cochains given by
their monomials of polynomial weight at most $q$. For a cochain
$u$ of degree $\deg v$ in $W_q$ let $\lambda_v(u)$ be the
coefficient of
\[
             T_v=y_{I\setminus\{i\}}e_i e_J
             \qquad\text{in }\widetilde{\dd}(\sigma u).
\]
This coefficient is taken before truncation. The polynomial
weight of $T_v$ is $q+\delta$ and every polynomial index in it
is at least $\delta$.

The functional kills every absolute boundary. Indeed, for
$u=\dd b$ the difference $\widetilde{\dd}(\sigma b)-\sigma u$ consists only
of terms of polynomial weight greater than $q$. None can yield
$T_v$ under $\widetilde{\dd}$, since a monomial yielding it by differentiation
of $y_s$ would have polynomial weight $q+\delta-s\le q$.
Now use $\widetilde{\dd}^2=0$.

Finally $\lambda_v(v)=1$ since $y_i$ comes first. If another
relative Vey monomial yields $T_v$, it must move an odd polynomial
index $s$ of $T_v$ back to the exterior list. The smallest odd
polynomial index is $i$, and all the remaining exterior indices
are greater than $i$. Choosing $s>i$ would leave the polynomial
index $i$ smaller than every exterior index, contrary to the
relative basis condition. Choosing any occurrence of $i$ recovers
the same $v$. Thus the functionals separate all the surviving
images. The unit survives in degree zero and all positive-degree
polynomial classes lie in the ideal, completing the proof.
\end{proof}

\begin{corollary}[Sharp range above the truncation degree]\label{sharp}
For every $q\ge1$, $j_q^m$ is injective for $2q<m\le 2q+4$.
For $q\ge2$,
\[
   \ker j_q^{2q+5}=[e_2]\,V_q,\qquad
   \dim\ker j_q^{2q+5}=\dim V_q-p(q),
\]
where $p$ is the partition function. This kernel is nonzero
for every $q\ge4$. For $q\le3$ the map is injective in every
degree above $2q$.
\end{corollary}
\begin{proof}
Every relative Vey monomial with an exterior letter has degree
at least $2(i+w)-1\ge 2q+1$. Pure polynomial products above
degree $2q$ vanish. The first possible generator of the ideal
in Theorem~\ref{kernel} has degree four and the next has degree
eight. This proves the asserted range and the formula for the
first possible kernel above $2q$.

In degree $2q+1$ equality in the degree bound forces a single
exterior letter $y_i$ and $w=q+1-i$. Multiplication by $e_2$
kills the $p(q)$ basis elements with $i=1$. For $i\ge3$ the new
weight $q+3-i$ is at most $q$ and adjoining the even index $2$
does not change the odd-index condition. These products are
distinct relative Vey basis elements, giving the dimension formula.

For $q\ge4$ put
\[
 P_q=\begin{cases}
 e_2^{q/2},&q\ \text{even},\\
 e_3 e_2^{(q-3)/2},&q\ \text{odd}.
 \end{cases}
\]
The relative Vey monomial $y_3P_q$ has degree $2q+5$.
Writing $P_q=e_2 Q_q$, we have in $W_q$
\[
   \dd(y_2y_3 Q_q)=y_3P_q-y_2e_3Q_q=y_3P_q
\]
since $e_3Q_q$ has weight $q+1$. For $q\le3$ a relative basis
monomial with $i=1$ always has $\delta=1$. The only other
possibility is $q=i=3$, when $e_J=e_2$ or $e_3$ and every
index in $J$ is again at least $\delta$. The separating
functionals apply in each case.
\end{proof}

For $q=4$ the example is precisely Nariman's. Injectivity
returns in degree fourteen, where every relative Vey monomial
has exterior part $y_1y_3$ and hence $\delta=1$.
For $q=5$ the term $-y_2 e_3 e_2$ in $\dd(y_2y_3e_2)$ survives truncation,
and $[y_3e_2^2]$ survives in $H^{13}(W_5)$ by the corollary.
Compare \cite[Corollary 1.1 and Remark 1.2]{KuosaRigid}.
The first kernel above degree ten occurs in degree fifteen,
where it is spanned by $[y_3e_3e_2]$. These formal statements
require no geometric realization theorem.

For a geometric application, assume Theorem~A of the preprint
\cite{KuosaRigid}. For every even $q\ge8$, the foliation there
detects the relative class
$[y_5e_2^{(q-2)/2}]$ in degree $2q+5$. Indeed, take
$n=q-2$, $I=\{5\}$ and $2k=q-2$ in the range of that theorem,
with $c_i$ there denoted here by $e_i$. Removing one factor
$e_2$ leaves a cocycle since $5+(q-4)>q$. Thus the class
belongs to $\ker j_q$ by Theorem~\ref{kernel}, although its
unframed characteristic class is nonzero.

\subsection*{The logical role of the assertions of Fuks}
Fuks uses the symbol $W_q$ for the Lie algebra of formal vector
fields. In our notation his framed
injectivity assertion \cite[Theorem 5.7]{Fuks} would give real
spanning by periods. His Theorem~5.8 asserts smooth variation for
each class outside the image of stabilization. We record precisely
why the latter, taken in full, would have stronger consequences
than the mere existence of a spanning set.

We have $H^d(W_{q+1})=0$ and $V_q\hookrightarrow H^d(W_q)$.
For the first assertion apply Vey's theorem with all exterior
indices allowed \cite[Theorem 2]{Godbillon}. See also
\cite[Proposition 5.5]{Hu23}. The first positive cohomology
degree of $W_{q+1}$ is $2q+3$.
The second follows from Corollary~\ref{sharp}. In degree $d$
the absolute Vey monomials have one exterior letter. Moving
its index into the polynomial produces exactly the monomials
of weight $q+1$ in the $q$ variables, since the smallest
index goes back into the exterior slot. For $q=5$ this gives
ten monomials of weight six in $e_1,\dots,e_5$,
one for each partition of six except $(6)$. Exactly $e_2^3$ and
$e_2e_4$ contain no odd factor.

Assume for this paragraph and the next the full variation
assertion for the framed model. Each nonzero element of $V_q$
then varies along a smooth family of transversely framed
foliations on some closed manifold. The framings lift the
individual classifying maps to $F_q$. Two different cohomology
values are distinguished by an integral cycle. Take a smooth singular
representative of that cycle. Pairing along the given smooth
family yields a smooth period curve since connections can be
chosen smoothly. Some velocity detects the combination. The
velocities from all such tests therefore span $V_q^*$, and the
argument of Section~\ref{conv} gives joint surjectivity already
on $H_d(F_q;\Z)$. This uses variation for all real combinations.

For $q\ge2$ Lemma~\ref{multiple} would then give spherical
surjectivity in every codimension under consideration. Realize
$v/m_q$ first, then multiply the cycle by $m_q$. A degree-one
map $T^d\to S^d$ and regularization would give the fixed torus
with trivial normal.

Fuks lists the two 1977 announcements in \textit{C. R. Acad. Sci.
Paris} \textbf{284}, A1017--A1019 and A1105--A1107
\cite[references 51--52]{Fuks}. In the 1978 account, both
Theorems 5.7 and 5.8 use Theorem~5.6 \cite[pp.~267--272]{Fuks}.
Fuks introduces the argument as a sketch on p.~268 and omits
further details on p.~270. We have not seen the errata insert
listed in \cite[reference 97]{Survey}. Hurder
\cite[pp.~16--17]{Survey} explicitly raises the problem of
completing that argument. See also \cite[Problem 5.8]{Hu23}
on framed injectivity. For the map from differentiable to ordinary
cohomology, see Connes and Moscovici \cite[(35), p.~50 of the preprint]{CM98}.
Accornero and Crainic \cite[Remark 6.4, p.~737]{AC} list
injectivity of the universal characteristic map for the full
pseudogroup as open, mentioning the 1977 announcement. We have not verified a complete proof of the
general variation assertion. Theorems~\ref{period} and \ref{fixed}
do not depend on these assertions. For $q\ge5$ we have not located
a prior unconditional proof of joint integral surjectivity in
Theorem~\ref{period} or of simultaneous realization on a fixed
pair in Theorem~\ref{fixed}. For $q=5$ the paired evaluations
of Lemma~\ref{pair} have rank six on $V_5$ and their differences
have rank five by Corollary~\ref{twolines}. Both $P_4$ and $P_5$
vanish on any list of three pairs of roots, allowing zero pairs.
Compare \cite[Remark 2.4]{Hu85} and the evaluation in
\cite[Theorem 3.1]{Metoki}. This rank calculation concerns
the specified evaluations on the relative space.
The spherical results for selected Vey classes in
\cite[Definition 2.6 and Theorem 2.7(b)]{Hu85} and
\cite[Section 12, Theorem 12.1]{Hu23} do not by themselves
determine the full eight-coordinate image. We have not located
an earlier proof of joint spherical surjectivity for all eight
relative periods independent of the general variation assertion
of Fuks and of conjectural connectivity.

There is also a conditional route to spherical surjectivity.
The Haefliger--Thurston conjecture \cite[Problem 2.1]{Hu23}
predicts that $F_q$ is $2q$-connected. The smooth case is asserted
in the research draft \cite[Theorem A]{Shin}. We discuss this
hypothesis only for comparison. Passing to the oriented
normal classifier does not change the homotopy fiber, since the
oriented space is the pullback along the orientation cover.
Under this connectivity hypothesis, in degree $d=2q+1$ only
the finite group $H_d(B\SO(q);\Z)$ can contribute in positive
base degree in the Serre sequence. Thus an integer multiple
of every integral homology class lifts to the fiber, with a common
multiplier. Hurewicz on the fiber and Theorem~\ref{period}
applied to the divided vector would give all spherical periods
in every codimension. None of our proofs uses this hypothesis.

\appendix
\section{A geometric proof on a connected sum}\label{fixproof}

This proof of Theorem~\ref{fixed} uses the normal splitting of
Section~\ref{normal}. It avoids Lemmas~\ref{multiple} and
\ref{uniform} but retains the codimension-two spherical input of
Section~\ref{conv}. We keep the number and topology of the
summands independent of the prescribed vector, so the use of
arbitrary integer multiples in Section~\ref{conv} needs a replacement.

\subsection*{A finite number of paired-root tests}
\begin{lemma}\label{laurent}
Let $f:(0,\infty)^l\to E$ be a vector-valued Laurent polynomial
with $r$ distinct nonconstant monomials. Every element of the span
of its differences is a sum of $2r$ differences of its values.
\end{lemma}
\begin{proof}
Choose an integer vector $h$ separating all exponents, including
zero, by dot product. The excluded hyperplanes cannot contain
all $(1,L,\ldots,L^{l-1})$ for positive integers $L$. Write
\[
 f(t^{h_1},\ldots,t^{h_l})=v_0+\sum_{j=1}^r v_j t^{m_j}.
\]
The exponents $m_j$ are distinct nonzero integers. Put
$c(t)=(t^{m_j})_j$. At $t_i=2^{i-1}$, $1\le i\le r$, the matrix
of velocities has entries $m_j(2^{m_j-1})^{i-1}$ in row $j$,
column $i$. Its determinant is a nonzero Vandermonde determinant
times $\prod_j m_j$.
The map $(u_i)\mapsto\sum_i(c(u_i)-c(t_i))$ has invertible
derivative at $(t_i)$, so its image contains a ball about zero.
Simultaneous dilation of all $u_i,t_i$ by $s>0$ multiplies the
$j$th coordinate by $s^{m_j}$. A target supported on the positive
exponents can thus be reached with $r$ differences by taking $s$
large, so the inverse dilation lies in the ball. Use small $s$
for the negative exponents. The linear map with columns $v_j$
finishes the proof since its image contains all differences of $f$.
\end{proof}

Apply this to Lemma~\ref{pair}, including $\rho$ among the variables
in odd weight. Here $r\le\binom{N+k-1}{k-1}$ by homogeneity of
the numerator in the $k$ roots. Thus $4r$ copies with fixed
orientations suffice for $W$, using identical parameter values
in any unused pair. Their oriented normals are fixed.

\subsection*{Assembling a fixed list}
We may use smooth Haefliger structures with a formal epimorphism
on a summand. Pullback by an arbitrary smooth map is allowed
for these structures, even at critical points. Suppose a family
on $S^3\times Z'$ as in Lemma~\ref{stableflat} has a nonconstant
scalar period.
Take the scalar period to be the coordinate on $V_q^*/(U+W)$
in the gluing case, or the coordinate on $V_1^*$ for the initial
family. The projected differences contain an interval about
zero by continuity. For any positive
integer $n$ pull back both members of a difference by the product
of a degree-$n$ map of $S^3$ and the identity. The difference is
multiplied by $n$ on the same pair of oppositely oriented summands.
The normal stays isomorphic to the same bundle, so an epimorphism
from one original foliation still exists. We have used no
transversality of the degree map.

Proceed by induction from $q=2$. For $q\ge3$, if $4\nmid N$,
realize the prescribed value modulo $U+W$ by this pair applied to
the iterated double. If $4\mid N$ omit the pair. Write the residual
vector as a sum in $W+U$ and use Lemma~\ref{laurent} for its
$W$ component. For $q=3$ use the same degree argument on $S^3$
for $G_1$, then multiply both members by $L$. For $q\ge4$ a
single $L\times M_{q-2}$ realizes the $U$ component by induction.
The normal of a product is the sum of the two pulled-back normals.
For $q=3$ this product uses a pulled-back structure on $S^3$.
Its periods follow from the product calculation by naturality.
In particular the restriction to $L$ times a point has nonzero
first Pontryagin number. Thus there is a fixed list of summands,
each with a fixed oriented normal admitting at least one epimorphism.
All vectors are now obtained as sums on this list.

\subsection*{Joining the summands}
Add one $T^d$ with the product foliation and zero periods if
needed to make the length $j$ of the list even. Use a further
parallelized $T^d$ as the central summand, with the translation
frame in a flat coordinate chart. Delete $j$ disjoint
balls in a coordinate ball of this torus and one ball from each
listed summand, with fixed oriented charts. Form the connected
sum using the same identifications for every vector.

We detail the two gluing problems separately. For the Haefliger
structures one can use the pinch map to the wedge of the summands.
Its fundamental class maps to the sum of their classes. Make
each classifying map constant at a common basepoint near its ball
by homotopy, taking the central map constant. Equivalently, on the
smooth structures first pull back by a smooth map homotopic to
the identity that collapses a neighborhood of the ball to a point.
The resulting constant germs are identified by oriented translations
in transverse coordinates. The normal on each summand retains its
isomorphism type under this pullback. To see that the assembled
normal is fixed, choose oriented frames on the balls of the fixed
model bundles. After identifying a summand normal with its model,
the difference of the two frames is a map on a disk into
$\mathrm{GL}_q^+(\R)$. On a smaller disk this change can be
extended by the identity outside the larger one. Contract its
argument to the center on an annulus and then join the constant
value to the identity, using smooth cutoffs. Hence the normal is
isomorphic to the fixed bundle $\nu_q$ glued using the model
frames. The $L$ slice may be chosen away from the deleted ball,
so $p_1(\nu_q)\ne0$ for $q\ge3$.

We next construct one epimorphism onto $\nu_q$. In the chosen
charts make the summand epimorphisms equal near each ball to the
projection $P:\R^d\to\R^q$. The same contraction works because
the space of epimorphisms is connected for $d>q$. Use $P$ on
the central torus outside the coordinate ball. In the torus
frame, inversion followed by a fixed reflection $R$ has tangent
transition, up to a positive scalar,
\[
 u(x)=R(I-2xx^t)\in\SO(d),\qquad x\in S^{d-1}.
\]
The scalar may be interpolated away on collars. Since $u(-x)=u(x)$
and the antipodal map has degree $-1$ for odd $d$, we have
$2[u]=0$ in $\pi_{d-1}\SO(d)$. There is no basepoint ambiguity
since a connected topological group is simple as a space.

On the punctured coordinate ball prescribe these rotations on
the inner spheres and the identity on the outer sphere. Relative
to the boundary one may attach arcs joining boundary components
to the outer sphere, then one $d$-cell. Indeed thickening the
standard disjoint joining arcs cuts the punctured ball to a ball.
The arcs extend by connectedness. The attaching sphere records
the oriented sum of the boundary classes, with the connecting
arcs changing basepoints only. This sum is zero since $j$ is
even. Extend the rotation map and smooth it relative to collars.
Composition with $P$ gives the desired epimorphism. This is a
sufficient extension in $\SO(d)$, without any necessity claim
for the corresponding problem in the space of epimorphisms.

Finally choose \emph{any} epimorphism $\omega:TM_q\to\nu_q$.
Use the normal identification just constructed and regularize
the assembled structure with $\omega$ as in Section~\ref{conv}.
Concordance preserves the pullbacks of the universal classes,
so the resulting foliation has the required periods.
This proves Theorem~\ref{fixed}.\hfill$\square$

\end{document}